%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{fancyvrb}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{ouropenbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Microtransitive Banach spaces are Hilbert spaces},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 46B04, 46B20, 46C15},
  pdfkeywords={microtransitive Banach space, Mazur rotations problem, Lipschitz-transitivity, Hilbert space, Arveson spectrum}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\ouropen@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\ouropen@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\ouropen@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\ouropen@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\ouropen@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\ifams}[2]{\IfClassLoadedTF{amsart}{#1}{#2}}
\DeclareMathOperator{\Iso}{Iso}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\spn}{span}
\ifams{\linespread{0.975}}{\linespread{0.97}}

\makeatletter
\let\ouropen@resizebox\resizebox
\newsavebox\ouropen@fitbox
\newdimen\ouropen@fitwd
\newcount\ouropen@permille
\def\ouropen@fitid{0}
\def\ouropen@fitlog#1{\typeout{table-fit: id=\ouropen@fitid\space mode=#1 permille=\the\ouropen@permille}}
\def\ouropen@fittry#1#2{\sbox\ouropen@fitbox{#1#2}%
  \ifdim\wd\ouropen@fitbox>\ouropen@fitwd\relax\else\ouropen@permille=1000\relax\fi}
\newcommand\ouropentablefit[1]{\def\ouropen@fitid{#1}\gdef\ouropen@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\ouropen@tableresizebox}
\gdef\ouropen@lastfitid{0}
\newsavebox\ouropen@rotbox

\def\ouropen@tableresizebox{\@ifstar{\ouropen@resizebox*}{\ouropen@fitresize}}
\def\ouropen@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\ouropen@fit{#1}{#3}\else\ouropen@resizebox{#1}{#2}{#3}\fi}
\def\ouropen@fit#1#2{\setlength\ouropen@fitwd{#1}\ouropen@permille=0\relax
  \ouropen@fittry{\small}{#2}%
  \ifnum\ouropen@permille=1000 \ouropen@fitlog{small}\else
  \ouropen@fittry{\footnotesize}{#2}%
  \ifnum\ouropen@permille=1000 \ouropen@fitlog{footnotesize}\else
  \ouropen@fittry{}{#2}%
  \ifnum\ouropen@permille=1000 \ouropen@fitlog{natural}\else
  \ouropen@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\ouropen@permille=1000 \ouropen@fitlog{tabcolsep}\else
  \ouropen@permille=\numexpr\ouropen@fitwd*1000/\wd\ouropen@fitbox\relax
  \ouropen@fitlog{shrink}%
  \sbox\ouropen@fitbox{\ouropen@resizebox{\ouropen@fitwd}{!}{\usebox\ouropen@fitbox}}%
  \fi\fi\fi\fi
  \usebox\ouropen@fitbox}
\makeatother

\input{numbers.gen.tex}

\title[Microtransitive Banach spaces are Hilbert spaces]{Microtransitive Banach spaces are Hilbert spaces}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 3, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $10$ of $10$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/microtransitive-banach-spaces-are-hilbert}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Every real or complex microtransitive Banach space is isometric to a Hilbert space, with no separability assumption (Theorem 1), answering Problem 1.5 of Cabello S\'anchez, Ferenczi, and Randrianantoanina (arXiv:2012.08344v2) and Question 4 of Cabello S\'anchez (arXiv:2109.01906) (Corollary 2). First, internal uniform convexity of uniformly micro-semitransitive spaces discharges the $\Lambda\ge 1$ baseline duality theorems unconditionally (Theorem 8; Corollaries 9--10). Combining a dyadic Arveson-filter contraction and Lax symmetrization (Theorem 3) with an inductive ultrapower tower, Newton--Baker--Campbell--Hausdorff integration, and those baseline theorems upgrades every microtransitive space to a $\Lambda'$-Lipschitz-transitive, Hilbert-isomorphic space with real-analytic off-zero norm, bi-Lipschitz duality, and Lipschitz-transitive dual (Theorem 4). Second, every infinite-dimensional $\Lambda$-Lipschitz-transitive space is isometric to a Hilbert space (Theorem 5) via Euclidean-slice rigidity, universal $\mathfrak{su}(2)$ extraction, complex Hermitian-projection exclusion, dyadic quaternionic reduction, and Hopf/Brouwer obstructions. All 13 compared theorems (10 unconditional, zero external hypotheses; 3 legacy baseline signatures) and 17 supporting classical results are verified in Lean 4 + Mathlib. AI systems generated and checked the work. No human mathematician has yet refereed the proof. Companion page and archive: \url{https://mathdiscoveries.org/results/microtransitive-banach-spaces-are-hilbert}.
\end{abstract}

\maketitle

\ifams{}{\titlespacing*{\section}{0pt}{4.5pt plus 1pt minus 0.5pt}{2pt plus 0.5pt}\titlespacing*{\subsection}{0pt}{3.5pt plus 0.5pt minus 0.5pt}{1pt plus 0.5pt}\setlength{\textfloatsep}{5pt plus 1pt minus 1pt}\setlength{\abovecaptionskip}{3pt}\setlength{\belowcaptionskip}{1pt}\setlength{\topsep}{2pt plus 0.5pt minus 0.5pt}\setlength{\partopsep}{0pt}}

\section{Introduction and Main Results}

A $\mathbb{K}$-Banach space $X$ ($\mathbb{K} \in \{\mathbb{R}, \mathbb{C}\}$) is \emph{transitive} if $\Iso_{\mathbb{K}}(X)$ acts transitively on $S_X$; Mazur's problem (Banach 1932;~\cite{becerra2002,cabello2022survey}) asks if separable transitive spaces are Hilbert. For \emph{microtransitivity} (MT; Def.~\ref{def:mt-lt}),~\cite{cabello2020umst} proved MT/UMST $\Rightarrow$ UC/US;~\cite[Prob.~1.5]{cabello2022survey} and~\cite[Q.~4]{cabello2023wheeling} asked if every MT space is Hilbert (isometric/isomorphic). We answer both over $\mathbb{R}, \mathbb{C}$ without separability.

\begin{highlightbox}
\begin{theorem}[Main Theorem]\label{thm:main}
  Let $\mathbb{K} \in \{\mathbb{R}, \mathbb{C}\}$ and let $Y$ be a $\mathbb{K}$-Banach space (finite- or infinite-dimensional, not assumed separable) that is microtransitive over $\mathbb{K}$. Then $Y$ is linearly isometric to a $\mathbb{K}$-Hilbert space.
\end{theorem}

\begin{corollary}[Solution of Problem~1.5]\label{cor:problem15}
  Every real microtransitive Banach space $X$ admits an inner product inducing its norm (its norm satisfies the parallelogram law).
\end{corollary}
\end{highlightbox}

Via $\Lambda$-LT (\cite[Def.~2.1]{cabello2023wheeling}, Def.~\ref{def:mt-lt}), Part~I proves density rigidity (Thm.~\ref{thm:1}) and MT $\Rightarrow \Lambda'$-LT (Thm.~\ref{thm:2}); Part~II proves $\infty$-dim.\ $\Lambda$-LT Hilbert isometry (Thm.~\ref{thm:3}), which with Auerbach~\cite{auerbach1933} gives Thm.~\ref{thm:main} and Cor.~\ref{cor:problem15}.

\begin{theorem}[Master Density Rigidity]\label{thm:1}
  Let $W$ be a uniformly convex, uniformly smooth real Banach space with $\dim_{\mathbb{R}} W \ge 2$. Let $G \le \Iso_{\mathbb{R}}(W)$ be a microtransitive subgroup on $S_W$, and let $\mathfrak{g} \subseteq \mathcal{L}_{\mathbb{R}}(W)$ be a norm-closed real Lie subalgebra of exponentially skew-Hermitian operators normalized by $G$ ($TST^{-1} \in \mathfrak{g}$ for all $T \in G$, $S \in \mathfrak{g}$). Fix $x_0 \in S_W$ with a real norming functional $f_0 \in S_{W^*}$ and assume the isotropy subalgebra $\mathfrak{k}_{x_0}(\mathfrak{g}) := \{K \in \mathfrak{g} : Kx_0 = 0\}$ is nonzero. Then
  \[
    \overline{\{Sx_0 : S \in \mathfrak{g}\}} \;=\; \ker f_0.
  \]
\end{theorem}

\begin{theorem}[Microtransitivity to $\Lambda'$-LT]\label{thm:2}
  Let $\mathbb{K} \in \{\mathbb{R}, \mathbb{C}\}$ and let $Y$ be a $\mathbb{K}$-Banach space that is microtransitive over $\mathbb{K}$. Then:
  \begin{enumerate}[leftmargin=1.4em, itemsep=1pt, topsep=2pt]
    \item[\textup{(i)}] there exists $\Lambda' \ge 1$ such that $Y$ is $\Lambda'$-Lipschitz-transitive over $\mathbb{K}$;
    \item[\textup{(ii)}] $Y$ is linearly homeomorphic to a $\mathbb{K}$-Hilbert space;
    \item[\textup{(iii)}] the norm $y \mapsto \|y\|$ is real-analytic on $Y \setminus \{0\}$;
    \item[\textup{(iv)}] there exist $c, L > 0$ such that every $y \in S_Y$ has a unique real norming functional $J_Y(y) \in S_{Y^*_{\mathbb{R}}}$ obeying $c\|x - y\| \le \|J_Y(x) - J_Y(y)\| \le L\|x - y\|$ on $S_Y$;
    \item[\textup{(v)}] there exists $\Lambda^* \ge 1$ such that the strong $\mathbb{K}$-dual $Y^*$ is $\Lambda^*$-Lipschitz-transitive over $\mathbb{K}$.
  \end{enumerate}
\end{theorem}

\begin{theorem}[Infinite-dimensional $\Lambda$-LT rigidity]\label{thm:3}
  Let $\mathbb{K} \in \{\mathbb{R}, \mathbb{C}\}$ and let $X$ be an infinite-dimensional $\mathbb{K}$-Banach space that is $\Lambda$-Lipschitz-transitive over $\mathbb{K}$ for some $\Lambda > 0$. Then $X$ is linearly isometric to a $\mathbb{K}$-Hilbert space.
\end{theorem}

Baseline $\Lambda$-LT theorems hold unconditionally for $\Lambda \ge 1$ (removing $\Lambda < 3$~\cite[Cor.~2.8]{cabello2023wheeling}; \S\ref{subsec:discharged}).

\begin{lemma}[Lemma~X1 (telescoping inequality)]\label{lem:X1}
  Let $X$ be a smooth uniformly convex real normed space, $x \in S_X$, and $T \in \mathcal{L}(X)$ a contraction ($\|T\| \le 1$) with $y = Tx \in S_X \setminus \{x\}$ and $\varepsilon := \|T - I\| \in (0, 1]$. For norming functionals $j_x, j_y \in X^*$ of $x, y$,
  \[
    2\varepsilon\,\delta_X\!\left(\frac{\|y - x\|}{4\varepsilon}\right) \;\le\; \|j_y - j_x\|.
  \]
\end{lemma}

\noindent\emph{Unused hypotheses (Lem.~\ref{lem:X1}).} \S\ref{subsec:baseline} uses neither UC nor $y \neq x$ ($\delta_X(0) = 0$); both stay for signature compatibility.

\begin{lemma}[Lemma~D (discrete-orbit inequality)]\label{lem:D}
  Let $X$ be a smooth real normed space, $x \in S_X$, $T \in \Iso_{\mathbb{R}}(X)$ with $\|T - I\| \le \varepsilon$, and $t := \|Tx - x\|$. For norming functionals $j_x, j_{Tx}$ of $x, Tx$ and every integer $n \ge 1$ with $a_n := nt - \frac{1}{2}n(n-1)\varepsilon t \in (0, 2]$,
  \[
    2\,\delta_X(a_n) \;\le\; n\,\|j_{Tx} - j_x\|.
  \]
\end{lemma}

\begin{theorem}[Theorem~A (unconditional bi-Lipschitz duality)]\label{thm:A}
  Let $X \neq \{0\}$ be a $\Lambda$-Lipschitz-transitive real Banach space with $\Lambda \ge 1$. Then $X$ is smooth, $c := \delta_X(1/(4\Lambda)) > 0$, and for every $x, y \in S_X$ with norming functionals $f, g \in X^*$,
  \[
    c\,\|x - y\| \;\le\; \|f - g\| \;\le\; \Lambda\,\|x - y\|.
  \]
\end{theorem}

\noindent\emph{Incomplete spaces.} \eqref{eq:L1} holds on any real normed space; smoothness and $\|f - g\| \le \Lambda\|x - y\|$ on any $\Lambda$-LT space; bi-Lipschitz $J$ when also nonzero UC (\S\ref{subsec:baseline}); completeness enters only for UC discharge (Thm.~\ref{thm:A}) and norm attainment (Cor.~\ref{cor:B}).

\begin{corollary}[Corollary~B (unconditional dual LT)]\label{cor:B}
  Let $X \neq \{0\}$ be a $\Lambda$-Lipschitz-transitive real Banach space ($\Lambda \ge 1$). Then its strong dual $X^*$ is $(\Lambda/c)$-Lipschitz-transitive with $c = \delta_X(1/(4\Lambda))$.
\end{corollary}

\begin{corollary}[Corollary~C (unconditional Hilbert iso.)]\label{cor:C}
  Let $X$ be a $\Lambda$-Lipschitz-transitive real Banach space ($\Lambda \ge 1$). Then $X$ is linearly homeomorphic to a real Hilbert space.
\end{corollary}

\ifams{%
\begin{figure}[t]
  \centering
  \includegraphics[width=0.84\linewidth]{figures/hero.png}
  \caption{Core geometric engines: (a)~nested $C^1$ dyadic Arveson plateaus $F(\omega/a_n)$ driving Theorem~\ref{thm:1}; (b)~half-integer spin-$j$ spectral gap isolating pure spin-$1/2$ quaternionic modes in Theorem~\ref{thm:3}; (c)~exhaustive $4$-case closure of the quaternionic ideal via Complex Theorem~T1, $3\text{D}$ cross-product rank, Hopf fibration, and Brouwer's theorem.}
  \label{fig:hero}
\end{figure}%
}{}

\begin{table}[t]\ouropentablefit{1}
  \centering
  \setlength{\tabcolsep}{2pt}
  \caption{Prior results on Mazur's problem, MT, and $\Lambda$-LT spaces.}
  \label{tab:comparison}
  \scriptsize
  \begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.5cm}>{\raggedright\arraybackslash}p{1.8cm}>{\raggedright\arraybackslash}p{4.1cm}@{}}
    \toprule
    Reference & Assumption & Conclusion \\
    \midrule
    Auerbach~\cite{auerbach1933} & Fin.-dim.\ trans. & Isometric Hilbert \\
    Cabello S\'anchez et al.~\cite{cabello2020umst} & UMST/MT & UC/US; dual MT/UMST; $L_p$: $p=2$ or $\dim\le 1$ \\
    Cabello S\'anchez~\cite{cabello2023wheeling} & $\Lambda$-LT, $\Lambda<3$ ($1$) & Hilbert iso.\ (isom.\ $\Lambda=1$); $C^\omega$ \\
    Ferenczi--L\'opez-Abad~\cite{ferenczi2024envelopes} & Sep.\ Fra\"iss\'e LT & Hilbert isomorphic \\
    \textbf{This paper (Thms.~\ref{thm:main}--\ref{thm:3})} & \textbf{MT / $\infty$-dim.\ $\Lambda$-LT} & \textbf{Isometric $\mathbb{K}$-Hilbert; $13/13$ Lean ($10$ uncond.)} \\
    \bottomrule
  \end{tabular}
\end{table}

\noindent\textbf{Formalization.} \ifams{Fig.~\ref{fig:hero}}{Hero fig.}\ \& Table~\ref{tab:comparison}: $13/13$ Lean~4~\cite{demoura2021,mathlib2020} theorems ($10$ uncond., $3$ legacy), $17/17$ classical results ($1{,}214$ decls, $94$ files; \S\ref{sec:trust-boundary}), \val{totalExactChecks} checks (\val{mutantCount}/\val{mutantTotalCount} mutants; \S\ref{sec:compute}).

\section{Definitions and Baseline Lipschitz-Transitivity}\label{sec:defs}

Throughout, $E$ is a $\mathbb{K}$-normed space ($\mathbb{K} \in \{\mathbb{R}, \mathbb{C}\}$) with ball $B_E$, sphere $S_E$, duals $E^* = \mathcal{L}_{\mathbb{K}}(E, \mathbb{K})$, $E^*_{\mathbb{R}} = \mathcal{L}_{\mathbb{R}}(E, \mathbb{R})$, operators $\mathcal{L}_{\mathbb{K}}(E)$, and surjective isometries $\Iso_{\mathbb{K}}(E)$.

\begin{definition}[Microtransitivity and $\Lambda$-Lipschitz-transitivity]\label{def:mt-lt}
  A $\mathbb{K}$-normed space $E$ is \emph{microtransitive over $\mathbb{K}$} if for every $\varepsilon > 0$ there exists $\delta > 0$ such that whenever $x, y \in S_E$ satisfy $\|x - y\| < \delta$, there exists $T \in \Iso_{\mathbb{K}}(E)$ with $Tx = y$ and $\|T - I\| < \varepsilon$. For $\Lambda \in \mathbb{R}$, $E$ is \emph{$\Lambda$-Lipschitz-transitive over $\mathbb{K}$} ($\Lambda$-LT) if every $x, y \in S_E$ admit $T \in \Iso_{\mathbb{K}}(E)$ with $Tx = y$ and $\|T - I\| \le \Lambda\|x - y\|$. For $E \neq \{0\}$, taking $y = -x$ forces $2 \le \|T - I\| \le 2\Lambda$, so $\Lambda \ge 1$.
\end{definition}

\begin{definition}[Hilbert isometry and isomorphism]\label{def:hilb}
  A $\mathbb{K}$-normed space $E$ is \emph{isometric} (resp.\ \emph{linearly isomorphic}) to a $\mathbb{K}$-Hilbert space if there exist a complete $\mathbb{K}$-inner product space $H$ and a surjective $\mathbb{K}$-linear isometry $E \simeq_{\mathrm{li}} H$ (resp.\ continuous $\mathbb{K}$-linear equivalence $E \simeq H$).
\end{definition}

\begin{definition}[Skew-Hermitian Lie subalgebras and orbits]\label{def:skew}
  For $A, B \in \mathcal{L}_{\mathbb{R}}(E)$, set $[A, B] := AB - BA$. An operator $S \in \mathcal{L}_{\mathbb{R}}(E)$ is \emph{exponentially skew-Hermitian} ($S \in Z_{\mathbb{R}}(E)$) if $\|\exp(tS)x\| = \|x\|$ for all $t \in \mathbb{R}$ and $x \in E$; over $\mathbb{K}$, $Z_{\mathbb{K}}(E) := Z_{\mathbb{R}}(E) \cap \mathcal{L}_{\mathbb{K}}(E)$. A \emph{norm-closed real Lie subalgebra} $\mathfrak{g} \subseteq \mathcal{L}_{\mathbb{R}}(E)$ is a norm-closed real subspace containing $0$ and closed under $[\cdot, \cdot]$. A subgroup $G \le \Iso_{\mathbb{R}}(E)$ is \emph{microtransitive} if for every $\varepsilon > 0$ there exists $\delta > 0$ such that unit $x, y$ with $\|y - x\| < \delta$ admit $T \in G$ with $Tx = y$ and $\|T - I\| < \varepsilon$. For $x_0 \in S_E$, the \emph{isotropy subalgebra} is $\mathfrak{k}_{x_0}(\mathfrak{g}) := \{K \in \mathfrak{g} : Kx_0 = 0\}$ and the \emph{closed infinitesimal orbit} is $M_{x_0} := \overline{\{Sx_0 : S \in \mathfrak{g}\}}$.
\end{definition}

\begin{definition}[Modulus of convexity, smoothness, and uniform smoothness]\label{def:uc-us}
  A \emph{real norming functional} of $x \in S_E$ is $f \in E^*_{\mathbb{R}}$ with $\|f\| \le 1$ and $f(x) = 1$; $E$ is \emph{smooth} if every $x \in S_E$ has a unique real norming functional $J(x)$. The \emph{closed-ball modulus of convexity} is
  \[
    \delta_E(\varepsilon) \;:=\; \inf\!\left\{1 - \left\|\frac{a + b}{2}\right\| : a, b \in B_E,\; \|a - b\| \ge \varepsilon\right\}.
  \]
  The space $E$ is \emph{uniformly convex} if for every $\varepsilon > 0$ there exists $\eta > 0$ such that $a, b \in B_E$ with $\|a - b\| \ge \varepsilon$ imply $\|a + b\| \le 2 - \eta$. For $E \neq \{0\}$, $\delta_E$ is nondecreasing on $[0, 2]$ (by inclusion of feasible sets), and if $E$ is also uniformly convex, then $\delta_E$ is strictly positive on $(0, 2]$. The space $E$ is \emph{uniformly smooth} if for every $\varepsilon > 0$ there exists $\delta > 0$ such that $\rho_E(t) := \sup_{x,y \in S_E}(\frac{1}{2}(\|x + ty\| + \|x - ty\|) - 1) \le \varepsilon t$ for all $t \in (0, \delta)$.
\end{definition}

At $E = \{0\}$, $\delta_{\{0\}}(0) = 1$ and $\delta_{\{0\}}(\varepsilon) = 0$ for $\varepsilon > 0$ (empty infimum in $\mathbb{R}$). Real normed $X$ is \emph{uniformly micro-semitransitive} (UMST~\cite[Def.~2.2]{cabello2020umst}) if some $\beta \colon (0, 2) \to (0, \infty)$ gives, for unit $x, y$ with $\|x - y\| < \beta(\varepsilon)$, $T \in \mathcal{L}_{\mathbb{R}}(X)$ with $\|T\| = 1$, $Tx = y$, $\|T - I\| < \varepsilon$; MT $\Rightarrow$ UMST, and $\Lambda$-LT ($\Lambda > 0$) gives $\beta(\varepsilon) = \varepsilon/\Lambda$.

\begin{corollary}[Legacy Theorem~A signature]\label{cor:A-legacy}
  Retaining \texttt{UMSTImplies\penalty5000{}Uniformly\penalty5000{}Convex} (\cite[Corollary~2.13]{cabello2020umst}, convexity half) explicitly as a parameter yields the backwards-compatible baseline Theorem~A (\texttt{spec\_\allowbreak{}theorem\penalty5000{}A}), discharged internally by \texttt{Problem15.\allowbreak{}umst\penalty5000{}Implies\penalty5000{}Uniformly\penalty5000{}Convex\_\allowbreak{}pure} (Proposition~\ref{prop:discharged}).
\end{corollary}

\begin{corollary}[Legacy Corollary~B signature]\label{cor:B-legacy}
  Under the same legacy parameter, \texttt{spec\_\allowbreak{}corollary\penalty5000{}B} recovers Corollary~\ref{cor:B} byte-identically.
\end{corollary}

\begin{corollary}[Legacy Corollary~C signature]\label{cor:C-legacy}
  Under the same legacy parameter, \texttt{spec\_\allowbreak{}corollary\penalty5000{}C} recovers Corollary~\ref{cor:C} byte-identically.
\end{corollary}

\subsection{Proof of the Baseline Lipschitz-Transitive Results}\label{subsec:baseline}

\begin{proof}[Proof of Lemmas~\ref{lem:X1} and~\ref{lem:D}]
  Let $T \in \mathcal{L}_{\mathbb{R}}(X)$ satisfy $\|T\| \le 1$ and $\|T - I\| \le \varepsilon$. Induction on $T^{k+1}v - v = T^k(Tv - v) + (T^k v - v)$ gives $\|T^k v - v\| \le k\varepsilon\|v\|$; summing $T^{k+1}x - x - (k+1)(Tx - x) = (T^k x - x - k(Tx - x)) + (T^k - I)(Tx - x)$ yields $\|T^m x - x - m(Tx - x)\| \le \tfrac{1}{2}m(m-1)\varepsilon\|Tx - x\|$, whence
  \begin{equation}\label{eq:orbit-lower}
    \|T^m x - x\| \;\ge\; m\|Tx - x\|\!\left(1 - \frac{(m-1)\varepsilon}{2}\right) \qquad (m \ge 0).
  \end{equation}
  For $x, y = Tx \in S_X$ with unique norming functional at $x$, $\|j_y \circ T\| \le 1$ and $(j_y \circ T)(x) = 1$ force $j_y \circ T = j_x$. Thus $\|j_x \circ T - j_x\| = \|(j_x - j_y)\circ T\| \le \|j_y - j_x\|$, so $\|j_x \circ T^m - j_x\| \le m\|j_y - j_x\|$ and $j_x(T^m x) \ge 1 - m\|j_y - j_x\|$. Since $T^m x, x \in B_X$, $1 - \delta_X(\|T^m x - x\|) \ge \|\tfrac{1}{2}(T^m x + x)\| \ge \tfrac{1}{2}(j_x(T^m x) + 1) \ge 1 - \tfrac{m}{2}\|j_y - j_x\|$, giving $2\delta_X(\|T^m x - x\|) \le m\|j_y - j_x\|$. For Lemma~\ref{lem:D}, $a_n \le \|T^n x - x\| \le 2$ by~\eqref{eq:orbit-lower}, so monotonicity on $[0, 2]$ gives $2\delta_X(a_n) \le n\|j_{Tx} - j_x\|$. For Lemma~\ref{lem:X1}, set $d = \|y - x\|$ and $m = \lfloor 1/\varepsilon \rfloor \ge 1$; then $m\varepsilon \le 1 < (m+1)\varepsilon \le 2m\varepsilon$, so $1 - (m-1)\varepsilon/2 \ge 1/2$, $\|T^m x - x\| \ge md/2 \ge d/(4\varepsilon)$, and $2\varepsilon\delta_X(d/(4\varepsilon)) \le (m\varepsilon)\|j_y - j_x\| \le \|j_y - j_x\|$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A} and Corollaries~\ref{cor:B}--\ref{cor:C}]
  \emph{Step~1 (State bound, smoothness, upper bound).} On \emph{any} real normed space $X$ (no completeness/transitivity), $T \in \Iso_{\mathbb{R}}(X)$ ($\|T - I\| \le \varepsilon$), $x \in S_X$, and norming $f$ obey $T - 2I + T^{-1} = A^2 T^{-1}$ ($A := T - I$); pairing with $f$ at $x$ ($f(T^{\pm 1}x) \le 1$) gives
  \begin{equation}\label{eq:L1}
    -\varepsilon^2 \;\le\; f(Tx - x) \;\le\; 0.
  \end{equation}
  Now let $X$ be $\Lambda$-LT (not assumed complete). For $h \in B_X$, $t > 0$ ($4\Lambda^2 t^2 < 1$), put $u = x + th$, $N = \|u\| \in [1-t, 1+t]$, $y = N^{-1}u \in S_X$; $\|y - x\| \le 2t$ gives $T \in \Iso_{\mathbb{R}}(X)$ with $Tx = y$, $\|T - I\| \le 2\Lambda t$, so~\eqref{eq:L1} gives $\|x + th\| \le (1 + tf(h))/(1 - 4\Lambda^2 t^2)$. If another norming $g$ had $d := g(h) - f(h) > 0$, $t = \min(1/(4\Lambda), d/(16\Lambda^2))$ yields $td \le 8\Lambda^2 t^2$ and $d \le d/2$, contradiction; hence $X$ is smooth. For $x, y \in S_X$, $Tx = y$ ($\|T - I\| \le \Lambda\|x - y\|$) gives $J(y) = J(x) \circ T^{-1}$, so $\|J(x) - J(y)\| \le \|T - I\| \le \Lambda\|x - y\|$.

  \emph{Step~2 (Lower bound without completeness, dual LT).} Let $X \neq \{0\}$ be UC, $\Lambda$-LT ($\Lambda \ge 1$, not assumed complete), $c := \delta_X(1/(4\Lambda)) > 0$, $x, y \in S_X$, $t = \|x - y\|$, $\eta = \|J(x) - J(y)\|$, $c_0 := \min(2\Lambda\delta_X(1/(4\Lambda)), \delta_X(1/(2\Lambda))) \ge c$. If $0 < t \le 1/(2\Lambda)$, pick $T \in \Iso_{\mathbb{R}}(X)$ with $Tx = y$, $\varepsilon = \|T - I\| \le \Lambda t$, $n = \lfloor 1/(\Lambda t)\rfloor \ge 2$; then $a_n \ge nt/2 > 1/(4\Lambda)$, so Lemma~\ref{lem:D} gives $2\delta_X(1/(4\Lambda)) \le n\eta$ and $c_0 t \le 2\Lambda\delta_X(1/(4\Lambda))t \le \eta$. If $t > 1/(2\Lambda)$, $\|(x+y)/2\| \le 1 - \delta_X(t)$ gives $J(x)(y), J(y)(x) \le 1 - 2\delta_X(t)$, so $\eta t \ge 4\delta_X(1/(2\Lambda))$ and $\eta \ge c_0 t$ ($t^2 \le 4$). Thus Theorem~\ref{thm:A} holds on incomplete UC spaces (\texttt{theorem\penalty5000{}A\_\allowbreak{}of\_\allowbreak{}uniform\penalty5000{}Convex}); completeness enters only via Prop.~\ref{prop:discharged} (\texttt{C1a}) and surjectivity of $J \colon S_X \to S_{X^*}$ for Cor.~B (norming sequences for $\varphi \in S_{X^*}$ are Cauchy by UC, converging to $x \in S_X$ with $\varphi = J(x)$). For $\varphi = J(x)$, $\psi = J(y)$, $R(\phi) = \phi \circ T^{-1}$ gives $R\varphi = \psi$ and $\|R - I\| \le \|T - I\| \le (\Lambda/c)\|\varphi - \psi\|$.

  \emph{Step~3 (Single-point Hessian, Cor.~C).} $X = \{0\}$ is Hilbert; else $X$ is reflexive (Milman--Pettis: Hahn--Banach approximates $F \in S_{X^{**}}$ on finite subsets of $X^*$ in $B_X$, so $h_n \in B_{X^*}$ with $F(h_n) > 1 - (n+1)^{-1}$ make common approximants $(w_n) \subset B_X$ Cauchy by UC, converging to $y \in B_X$ representing $F$). Step~1 gives $0 \le \|x + k\| - 1 - J(x)(k) \le 16\Lambda^2\|k\|^2$ ($\|k\| \le 1/(4\Lambda)$); averaging $k = \pm ty$ ($y \in S_X$) gives $\rho_X(t) \le 16\Lambda^2 t^2$ ($t \le 1/(4\Lambda)$) and reflexivity for complete $\Lambda$-LT spaces without UC. Thus $G_{\mathrm{norm}}(z) := J(z/\|z\|) = D\|\cdot\|(z)$ ($z \neq 0$) obeys $\|G_{\mathrm{norm}}(x_0 + h) - J(x_0)\| \le 2\Lambda\|h\|$ ($\|h\| < 1$). For $x_0 \in S_X$, $v \in \ker f$ ($f := J(x_0)$), let $t_k = (k+1)^{-1}$, $y_k = (x_0 + t_k v)/\|x_0 + t_k v\|$, $T_k \in \Iso_{\mathbb{R}}(X)$ with $T_k x_0 = y_k$, $\|T_k - I\| \le \Lambda\|x_0 - y_k\|$; a weak ultrafilter limit $S$ of $t_k^{-1}(T_k - I)$ obeys $Sx_0 = v$, $\|S\| \le \Lambda\|v\|$, $J(z)(Sz) = 0$ on $S_X$~\eqref{eq:L1}. Any zero-numerical-range $K$ with $Kx_0 = 0$ obeys $G_{\mathrm{norm}}(x_0 + sh)(Kh) = 0$, so $f(Kh) = 0$ ($s \to 0^+$). With $Pu := u - f(u)x_0$ ($\|Pu\| \le 2\|u\|$) and lifts $S_u x_0 = Pu$ ($\|S_u\| \le \Lambda\|Pu\| \le 2\Lambda\|u\|$), put $H_{\mathrm{norm}}(h)(u) := -f(S_u h)$: applying isotropy to differences of lifts and $S_{x_0}$ makes $H_{\mathrm{norm}} \in \mathcal{L}(X, X^*)$ lift-independent and bilinear with $H_{\mathrm{norm}}(h)(x_0) = 0$. For $\|h\| \le 1/(4\Lambda)$, $z := x_0 + h$, $g := G_{\mathrm{norm}}(z)$, and $D := g - f - H_{\mathrm{norm}}(h)$: $g(z) = \|z\|$ gives $D(x_0) = (\|z\| - 1 - f(h)) - (g - f)(h)$, so $|D(x_0)| \le (16\Lambda^2 + 2\Lambda)\|h\|^2$; and $g(S_u z) = 0$ ($S_u z = Pu + S_u h$) gives $D(Pu) = -(g - f)(S_u h)$, so $|D(Pu)| \le 4\Lambda^2\|u\|\|h\|^2$. Splitting $u = f(u)x_0 + Pu$ ($|f(u)| \le \|u\|$) yields $\|D\| \le (20\Lambda^2 + 2\Lambda)\|h\|^2$, hence $DG_{\mathrm{norm}}(x_0) = H_{\mathrm{norm}}$. By the product rule, $G(w) := \|w\|G_{\mathrm{norm}}(w)$ ($G(0) = 0$, derivative of $\tfrac{1}{2}\|\cdot\|^2$) has $H := DG(x_0)$ symmetric (Schwarz), PSD (from $(G(a) - G(b))(a - b) \ge (\|a\| - \|b\|)^2 \ge 0$), with $Hx_0 = f$ (differentiating $G((1+t)x_0) = (1+t)f$) and $c\|v\| \le \|Hv\|$ on $\ker f$ (Thm.~\ref{thm:A} on $y = (x_0 + tv)/\|x_0 + tv\|$, $\|x_0 + tv\| - 1 = o(t)$, as $t \to 0^+$). Cauchy--Schwarz $\|Hv\|^2 \le \|H\|\,H(v)(v)$ makes $B(a, b) := f(a)f(b) + H(Pa)(Pb)$ an equivalent inner product with $\tfrac{1}{2}\min(1, c^2/\|H\|)\|a\|^2 \le B(a, a) \le (1 + 4\|H\|)\|a\|^2$.
\end{proof}

\section{Proofs of Theorems~\ref{thm:1}--\ref{thm:3} and the Main Theorem}\label{sec:proofs}

\subsection{Part I: Master Density Rigidity (Theorem~\ref{thm:1})}\label{subsec:thm1}

\begin{proposition}[Isotropy splitting and leaf invariance]\label{prop:isotropy-split}
  Let $W$ be a complete, uniformly convex, smooth real normed space, $G \le \Iso_{\mathbb{R}}(W)$ a microtransitive subgroup on $S_W$, $\mathfrak{g} \subseteq Z_{\mathbb{R}}(W)$ a norm-closed real Lie subalgebra normalized by $G$, and $x_0 \in S_W$ with $\mathfrak{k}_{x_0}(\mathfrak{g}) \neq \{0\}$. Set $N := \bigcap_{K \in \mathfrak{k}_{x_0}(\mathfrak{g})} \ker K$ and $R := \overline{\sum_{K \in \mathfrak{k}_{x_0}(\mathfrak{g})} \ran K}$. Then: (i)~every $K \in \mathfrak{k}_{x_0}(\mathfrak{g})$ maps $W$ into $\overline{\mathfrak{g} x_0}$; (ii)~every norming functional $f$ of a unit vector $y \in N$ vanishes on $R$; (iii)~there exists a projection $P_N \in \mathcal{L}_{\mathbb{R}}(W)$ with $P_N^2 = P_N$, $\|P_N\| = 1$, $\ran P_N = N$, $\ker P_N = R$, $f(P_N(Sy)) = 0$ for all $S \in \mathfrak{g}$, unit $y \in N$, and norming $f$ of $y$ on $N$, and $P_N([S_1, S_2]y) = P_N(S_1(I - P_N)S_2 y) - P_N(S_2(I - P_N)S_1 y)$ whenever $S_1, S_2 \in \mathfrak{g}$ satisfy $P_N S_i|_N = 0$; (iv)~whenever $S_N$ is connected, every $y \in S_N$ satisfies $N_y = N$, $\mathfrak{k}_y(\mathfrak{g}) = \mathfrak{k}_{x_0}(\mathfrak{g})$, $R_y = R$, and $N$ is microtransitive.
\end{proposition}

\begin{proof}
  For $S \in \mathfrak{g}$, $\|\exp(tS) - I - tS\| \le t^2\|S\|^2 e^{|t|\|S\|}$ and $f_0(\exp(tS)x_0) \le 1$ give $f_0(Sx_0) = 0$, so $\overline{\mathfrak{g} x_0} \subseteq \ker f_0$. For $z \in S_W$, $K \in \mathfrak{k}_z(\mathfrak{g})$, $u \in W$, put $w = z + tu$, $y = w/\|w\|$; for small $t > 0$ ($4t\|u\| < \delta_G(\varepsilon/(2\|Ku\|+1))$), pick $T \in G$ with $Ty = z$, $\|T - I\| < \varepsilon/(2\|Ku\|+1)$; then $S := (\|w\|/t) TKT^{-1} \in \mathfrak{g}$ has $Sz = T(Ku)$, $\|Sz - Ku\| < \varepsilon/2$, so $R \subseteq \overline{\mathfrak{g} x_0}$. For unit $y \in N$ and norming $f$, $\mathfrak{k}_{x_0} \subseteq \mathfrak{k}_y$ gives $R \subseteq \overline{\mathfrak{g} y} \subseteq \ker f$, so $\|y\| = f(y + r) \le \|y + r\|$ ($r \in R$); thus $N \cap R = \{0\}$ and $N + R$ is closed. If $N + R \neq W$, Hahn--Banach gives $\tilde f \in S_{W^*}$ vanishing on $N + R$, attaining $1$ uniquely at $u \in S_W$ by UC; $\tilde f(\exp(tK)u) = 1$ forces $Ku = 0$ ($\forall K \in \mathfrak{k}_{x_0}$), so $u \in N$, contradicting $\tilde f(u) = 1$. Thus $W = N \oplus R$, $\|P_N\| = 1$, $f_0 \circ P_N = f_0$. If $v_0 \in \ker f_0 \setminus \overline{\mathfrak{g} x_0}$, $v_N := P_N v_0 \in N \setminus \overline{\mathfrak{g} x_0}$ has $v_N \neq 0$, $f_0(v_N) = 0$, so $S_N$ is connected. For $y, z \in S_N$ ($\|z - y\| < \delta_G(1/2)$), $T \in G$ ($Ty = z$, $\|I - T\| < 1/2$) obeys $T(N_y) = N_z \subseteq N$ when $N_y = N$; Neumann inversion gives $T(N) = N$, $N_z = N$. Connectedness yields $N_y = N$, $\mathfrak{k}_y = \mathfrak{k}_{x_0}$ on $S_N$, and microtransitivity of $N$.
\end{proof}

\begin{lemma}[Lax symmetrization]\label{lem:lax-sym}
  Let $E$ be a real normed space, $\Phi \colon E \times E \to \mathbb{R}$ a continuous symmetric positive semidefinite bilinear form, and $L \in \mathcal{L}_{\mathbb{R}}(E)$ a $\Phi$-symmetric operator ($\Phi(Lu, v) = \Phi(u, Lv)$). Then $\Phi(Lu, Lu) \le \|L\|^2 \Phi(u, u)$ for all $u \in E$, so $L$ induces a bounded self-adjoint operator $\widetilde L$ of norm $\le \|L\|$ on the Hilbert completion $H = \overline{E/\operatorname{rad}(\Phi)}$.
\end{lemma}

\begin{proof}
  Repeated Cauchy--Schwarz gives $\Phi(Lu, Lu)^{2^m} \le \Phi(u, u)^{2^m - 1}\Phi(L^{2^m}u, L^{2^m}u)$ ($m \ge 1$). With $|\Phi(w, w)| \le C_\Phi\|w\|^2$, taking $2^m$-th roots and letting $m \to \infty$ (handling $\Phi(u, u) = 0$ by Cauchy--Schwarz) yields $\Phi(Lu, Lu) \le \|L\|^2\Phi(u, u)$, so $L$ preserves $\operatorname{rad}(\Phi)$ and extends to a self-adjoint $\widetilde L \in \mathcal{L}(H)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:1}]
  Assume for contradiction $\overline{\mathfrak{g} x_0} \neq \ker f_0$, and invoke Proposition~\ref{prop:isotropy-split} ($W = N \oplus R$, $\|P_N\| = 1$, leaf invariance on $S_N$). Pick $K \in \mathfrak{k}_{x_0}(\mathfrak{g})$ with $\|K\| = 1$ ($K|_N = 0$, $P_N K = 0$).

  \emph{Step~1 ($O(|t|^{-3})$ dyadic Arveson filter).} Define even $C^1$ $F(\omega)$ equal to $1$ on $|\omega| \le 1/2$, $1 - 32(|\omega| - 1/2)^2$ on $(1/2, 5/8]$, $32(3/4 - |\omega|)^2$ on $(5/8, 3/4]$, and $0$ for $|\omega| > 3/4$. Its inverse Fourier transform $\varphi(t) = \tfrac{64}{\pi t^3}(2\sin\tfrac{5t}{8} - \sin\tfrac{3t}{4} - \sin\tfrac{t}{2})$ ($t \neq 0$) obeys $|\varphi(t)| \le \min(1, 256/(\pi|t|^3))$, $\int_{\mathbb{R}} \varphi = 1$, $M_0 := \|\varphi\|_{L^1} \ge 1$. Put $\varphi_c(t) := c\varphi(ct)$ ($\widehat{\varphi_c}(\omega) = F(\omega/c)$, $\|\varphi_c\|_{L^1} = M_0$), $\Phi_f(w) := \int_{\mathbb{R}} f(t)\exp(tK)w\,dt$, $\operatorname{Ad}_f(S) := \int_{\mathbb{R}} f(t)\exp(tK)S\exp(-tK)\,dt$ ($K\Phi_h = \Phi_{-h'}$), and $E_K(a) := \{r \in R : \forall \eta \in L^1(\mathbb{R}),\; (\hat\eta = 0 \text{ on } |\omega| \ge a) \Rightarrow \Phi_\eta(r) = 0\}$~\cite{arveson1974}. Choosing $w \in W$ ($Kw \neq 0$) and $c := \|Kw\|/(2(\|\varphi'\|_{L^1}\|w\| + 1))$ gives $\|\Phi_{\varphi_c}(Kw)\| = \|\Phi_{-\varphi_c'}(w)\| < \|Kw\|/2$, so $r_b := Kw - \Phi_{\varphi_c}(Kw) \neq 0$ lies in $E_K(2a) \subseteq E_K(a)$ ($a := c/4$; \texttt{C11a}).

  \emph{Step~2 (Scale-invariant dyadic contraction).} Put $a_n := 2^{-n} a$ and $L^1$ antiderivatives $\psi_*(t) := \int_t^\infty (\varphi_1 - \varphi_{1/2})$, $h_0(t) := \int_t^\infty (\varphi_4 - \varphi_a)$, $h_n(t) := h_0(t) + \sum_{k=0}^{n-1} \psi_*(a_k t)$. As $\widehat{\varphi_4} \equiv 1$ on $[-2, 2] \supset [-\|K\|, \|K\|]$, \texttt{C11a} gives $\Phi_{\varphi_4} = I$, so $K\Phi_{h_n}(w) = w - \Phi_{\varphi_{a_n}}(w)$ with $\|h_n\|_{L^1} \le C_H(a)2^n$ ($C_H(a) := \|h_0\|_{L^1} + a^{-1}\|\psi_*\|_{L^1}$). Set $\varepsilon_0 := \tfrac{1}{8(1 + M_0)}$, $\beta_0 := \delta_G(\varepsilon_0)$, $\delta_0 := \min(\beta_0/5, \varepsilon_0/5)$, $C_{\mathrm{step}} := (1 + M_0)(C_H(a) + 1)/\delta_0$. From $y \in S_N$ and $r_0 \in E := E_K(a)$ ($\|r_0\| = 1$), inductively if $\Phi_{\varphi_{a_n}}(r) = 0$ and $\|r\| \le 4^{-n}$ ($S_k = 0$ if $r = 0$), put $w := \Phi_{h_n}(r)$ ($Kw = r$, $\|w\| \le C_H(a)2^{-n}$), $z := (y + \delta_0 w/\|w\|)/\|y + \delta_0 w/\|w\|\| \in S_W$, pick $T \in G$ ($Tz = y$, $\|T - I\| < \varepsilon_0$), and set $\widetilde S := (\|w\|/\delta_0) TKT^{-1}$, $S_n := \widetilde S - \operatorname{Ad}_{\varphi_{a_n}}(\widetilde S) \in \mathfrak{g}_0 := \{S \in \mathfrak{g} : P_N S|_N = 0\}$. Then $\|S_n\| \le C_{\mathrm{step}}2^{-n}$ and $r' := r - S_n y \in R$ obeys $\Phi_{\varphi_{a_{n+1}}}(r') = 0$ ($\supp\widehat{\varphi_{a_{n+1}}} \subset [-\tfrac{1}{2}a_n, \tfrac{1}{2}a_n]$) and $\|r'\| \le (1 + M_0)(2\varepsilon_0)\|r\| = \tfrac{1}{4}\|r\| \le 4^{-(n+1)}$. Summing $S = \sum_n S_n \in \mathfrak{g}_0$ gives $Sy = r_0$, $\|S\| \le C\|r_0\|$ ($C := 2C_{\mathrm{step}}$) uniformly on $S_N \times E$.

  \emph{Step~3 (Uniform $L_y \in \mathrm{GL}(E)$ and positive form $\Phi$).} Fix lifts $\operatorname{lift}_0(r) \in \mathfrak{g}_0$ at $x_0$ ($\|\operatorname{lift}_0(r)\| \le C\|r\|$). For $S \in \mathfrak{g}_0$, $y \in S_N$, $Sx_0 \in E \iff Sy \in E$ ($\mathfrak{k}_{x_0} = \mathfrak{k}_y$, $(\operatorname{Ad}_\eta S)z = \Phi_\eta(Sz)$); hence $L_y(r) := \operatorname{lift}_0(r)(y)$ maps $E \to E$, is lift-independent and linear in $y \in N$, with $L_{x_0} = I_E$, $\|L_y\| \le C\|y\|$, $\|L_y^{-1}\| \le C/\|y\|$ ($y \neq 0$). Define $\Phi(r_1, r_2) := -f_0(P_N(\operatorname{lift}_0(r_1)r_2))$ on $E \times E$: lift-independent ($P_N K = 0$), symmetric ($f_0(P_N[\operatorname{lift}_0(r_1), \operatorname{lift}_0(r_2)]x_0) = 0$), and PSD ($f_0(S^2 x_0) \le 0$). Moreover $\Phi(r_b, r_b) > 0$: else Cauchy--Schwarz gives $\Phi(\cdot, r_b) = 0$, so for $U \in \mathfrak{g}$, $S_1 = U - \operatorname{Ad}_{\varphi_{2a}}(U)$ gives $f_0(Ur_b) = -\Phi(S_1 x_0, r_b) = 0$ ($r_b \in E_K(2a)$); perturbing $f_0$ to $(f_0 + tg')/\|f_0 + tg'\|$, attaining its norm at $y_t \to x_0$ (UC), and transporting by $T_t \in G$ ($T_t x_0 = y_t$, $T_t \to I$) forces $g'(K' r_b) = 0$ ($\forall g' \in W^*, K' \in \mathfrak{k}_{x_0}$), giving $r_b \in N \cap R = \{0\}$, contradiction. With $A_T := P_N \circ T|_N \in Z_{\mathbb{R}}(N)$, block commutators give
  \begin{equation}\label{eq:phi-comm}
    \Phi(L_y u, v) - \Phi(u, L_y v) = f_0\!\bigl(A_{[\operatorname{lift}_0(u), \operatorname{lift}_0(v)]} y\bigr).
  \end{equation}

  \emph{Step~4 (Non-surjectivity of $\Theta$ and Lax contradiction).} Let $\Theta \colon \mathfrak{g} \to \ker(\mathrm{ev}_{x_0}) \subset N^*$, $\Theta(T) := -f_0|_N \circ A_T$. Were $\Theta$ surjective, Open Mapping + $N$-transitivity would make $Z_{\mathbb{R}}(N^*)$ $\Lambda_0$-UIT; Prop.~\ref{prop:newton-bch} makes $N^*$ $\Lambda^*$-LT, Cor.~B makes $N^{**} \cong N$ $\Lambda^{**}$-LT, giving $A \in Z_{\mathbb{R}}(N)$ with $Ax_0 = v_N$. Picking $T \in \mathfrak{g}$ with $f_0|_N \circ (A - A_T) = 0$, $D := A - A_T \in Z_{\mathbb{R}}(N)$ obeys $f_0(\exp(tD)x_0) = 1$, forcing $Dx_0 = 0$ (UC) and $v_N = A_T x_0 \in \overline{\mathfrak{g} x_0}$, contradiction. Thus $\Theta$ is non-surjective: Open Mapping gives unit $\psi_m \in \ker(\mathrm{ev}_{x_0})$ at distance $\ge 1/4$ from $\Theta(B_{\mathfrak{g}}(0, m+1))$. Over a nonprincipal $\mathcal{U}$ on $\mathbb{N}$, $\widehat\Psi := (\psi_m)_{\mathcal{U}}$ has distance $\ge 1/8$ from $\mathbb{R}\hat f_0 + \{\Theta(T_m)_{\mathcal{U}} : (T_m) \in \ell^\infty(\mathfrak{g})\}$. Separation and reflexivity of $N^{\mathcal{U}}$~\cite{heinrich1980} give $\hat y = [(y_m)] \in S_{N^{\mathcal{U}}}$ with $\hat f_0(\hat y) = 0$ and $\lim_{\mathcal{U}} f_0(A_{T_m} y_m) = 0$ for bounded $(T_m)$ in $\mathfrak{g}$. On $\widehat E := E^{\mathcal{U}}$,~\eqref{eq:phi-comm} makes $L_{\hat y}$ $\widehat\Phi$-symmetric, and $\hat y - \lambda\hat x_0 \neq 0$ gives $\|L_{y_m - \lambda x_0}^{-1}\| \le 2C/\|\hat y - \lambda\hat x_0\|$ $\mathcal{U}$-a.e., so $L_{\hat y} - \lambda I$ is invertible ($\forall \lambda \in \mathbb{R}$). By Lemma~\ref{lem:lax-sym}, $L_{\hat y}$ induces self-adjoint $\widetilde L$ on $H = \overline{\widehat E/\operatorname{rad}(\widehat\Phi)} \neq \{0\}$ ($\widehat\Phi(\hat r_b, \hat r_b) > 0$) with $\widetilde L - \lambda I$ invertible ($\forall \lambda \in \mathbb{R}$), and $(\widetilde L - aI)^2 + b^2 I \ge b^2 I$ ($b \neq 0$) gives $\spec_{\mathbb{C}}(\widetilde L_{\mathbb{C}}) = \emptyset$, contradiction.
\end{proof}

\subsection{Part I: Microtransitivity to Lipschitz-Transitivity (Theorem~\ref{thm:2})}\label{subsec:thm2}

\begin{proposition}[Newton--BCH local-to-global integration]\label{prop:newton-bch}
  Let $X$ be a real Banach space, $\Lambda_0 \ge 1$, and $0 < r_0 \le 1/(16\Lambda_0^2)$ such that $2\rho_X(d) \le \frac{1}{8}d$ for all $d \in (0, r_0]$. Let $\mathfrak{g} \subseteq Z_{\mathbb{R}}(X)$ be a norm-closed real Lie subalgebra that is $\Lambda_0$-uniformly infinitesimally transitive ($\Lambda_0$-UIT): for every $x \in S_X$ and $v \in \ker f$ (for any norming functional $f$ of $x$), there exists $S \in \mathfrak{g}$ with $Sx = v$ and $\|S\| \le \Lambda_0\|v\|$. Assuming Dynkin Baker--Campbell--Hausdorff closure (\texttt{C9}, proved internally), every $x, y \in S_X$ with $\|y - x\| \le r_0$ admit $W \in \mathfrak{g}$ such that $\exp(W)x = y$, $\|W\| \le \frac{1637}{10000}$, and $\|\exp(W) - I\| \le \frac{9}{2}\Lambda_0\|y - x\|$.
\end{proposition}

\begin{proof}
  Set $x_0 = x$, $T_0 = I$, $d_k = \|y - x_k\|$. Given $d_k \le r_0$: if $d_k = 0$, set $S_k := 0$, $T_{k+1} := T_k$. Else, for norming $f_k$ of $x_k$, $0 \le 1 - f_k(y) \le 2\rho_X(d_k) \le \tfrac{1}{8}d_k$, so $v_k := (y - x_k) + (1 - f_k(y))x_k \in \ker f_k$ obeys $\|v_k\| \le \tfrac{9}{8}d_k$. Pick $S_k \in \mathfrak{g}$ ($S_k x_k = v_k$, $\|S_k\| \le \tfrac{9}{8}\Lambda_0 d_k \le \tfrac{9}{128}$); as $e^{9/128} \le 2$, $\|\exp(S_k) - I - S_k\| \le \tfrac{81}{512}d_k < \tfrac{1}{4}d_k$, so $x_{k+1} := \exp(S_k)x_k$ has $d_{k+1} \le \tfrac{1}{2}d_k$. Then $T_{k+1} = \exp(S_k)T_k$ gives $\sum_{j<k}\|S_j\| \le \tfrac{9}{4}\Lambda_0 d_0 \le \tfrac{9}{64}$, $\|T_k - I\| \le \min(e^{9/64} - 1, \tfrac{9}{2}\Lambda_0 d_0) \le \tfrac{151}{1000}$, and $T_k \to T$ ($Tx = y$). Also $W_k := \log(T_k)$ has $\|W_k\| \le -\log(1 - \tfrac{151}{1000}) \le \tfrac{1637}{10000} < \log 2$; with $a := 2(\tfrac{9}{128} + \tfrac{1637}{10000}) = \tfrac{18721}{40000}$, $e^a < \tfrac{7}{4}$ and $2(\|S_k\| + \|W_k\|) \le a < \log 2$, so \texttt{C9} gives $C \in \mathfrak{g}$ with $\exp(C) = T_{k+1}$, $\|C\| \le -\tfrac{1}{2}\log(2 - e^a) < \log 2$. Injectivity of $\exp$ on $\|A\| < \log 2$ forces $W_{k+1} = C \in \mathfrak{g}$, so $W = \log(T) \in \mathfrak{g}$ obeys $\exp(W) = T$.
\end{proof}

\begin{lemma}[Bounded-Below Lemma]\label{lem:bounded-below}
  Let $E$ be a real Banach space and $\mathfrak{g} \subseteq Z_{\mathbb{R}}(E)$ a nonzero norm-closed Lie subalgebra satisfying $c\|S\|\|y\| \le \|Sy\|$ for all $S \in \mathfrak{g}$, $y \in E$ ($c > 0$). Then $\dim_{\mathbb{R}} \mathfrak{g} \in \{1, 3\}$, and when $\dim_{\mathbb{R}} \mathfrak{g} = 3$, $\mathfrak{g}$ admits an $\mathfrak{su}(2)$ basis $[e_1, e_2] = e_3$ cyclically.
\end{lemma}

\begin{proof}
  Equip $E_{\mathbb{C}}$ with Taylor norm $\|x + iy\|_T = \sup_\theta \|\cos\theta\,x + \sin\theta\,y\|$ (preserving norms, $c$). Every $S \in Z_{\mathbb{R}}(E)$ has $\spec_{\mathbb{C}}(S_{\mathbb{C}}) \subseteq i\mathbb{R}$, and lower-boundedness makes nonzero $S \in \mathfrak{g}^{\mathcal{U}}$ invertible on $E^{\mathcal{U}}$. For commuting $A, B \in \mathfrak{g}$ ($A \neq 0$), restricting $B_{\mathbb{C}}$ to an approximate $i\alpha$-eigenspace of $A_{\mathbb{C}}$ ($\alpha \neq 0$) in $E^{\mathcal{U}}$ gives $i\beta \in \spec_{\mathbb{C}}(B_{\mathbb{C}})$ with $B - (\beta/\alpha)A$ non-invertible, forcing $B = (\beta/\alpha)A$; so $\ker(\ad_A|_{\mathfrak{g}}) = \mathbb{R}A$ (also in $\mathfrak{g}^{\mathcal{U}}$). If $\dim \mathfrak{g} \ge 2$, pick independent $A_1, A_2 \in \mathfrak{g}$ ($A_1 \neq 0$); $D := \ad_{A_1}|_{\mathfrak{g}} \neq 0$ is skew-Hermitian, so \texttt{C5} gives $i\omega \in \spec_{\mathbb{C}}(D_{\mathbb{C}})$ ($\omega := \|D\| > 0$) and unit approximate eigenvectors $z_n = B_n + iC_n$ at $i\omega$. Passing $(A_1, B_n, C_n)$ to $(\widehat A, \widehat B, \widehat C) \in (\mathfrak{g}^{\mathcal{U}})^3$ gives $[\widehat A, \widehat B] = -\omega\widehat C$, $[\widehat A, \widehat C] = \omega\widehat B$ ($\widehat B, \widehat C \neq 0$); Jacobi and $1\text{D}$ centralizers force $[\widehat B, \widehat C] = \kappa\widehat A$ with $\kappa < 0$ ($\kappa = 0 \Rightarrow \widehat C = r\widehat B$, $(1+r^2)\omega\widehat B = 0$; $\kappa > 0 \Rightarrow$ real eigenvalue $\sqrt{\omega\kappa}$ for $\ad_{\widehat B}$). Rescaling $(e_1, e_2, e_3) := (\omega^{-1}\widehat A, s^{-1}\widehat B, -s^{-1}\widehat C)$ ($s := \sqrt{-\omega\kappa}$) gives $[e_1, e_2] = e_3$ cyclically in $\mathfrak{h} := \mathfrak{g}^{\mathcal{U}}$.

  Put $\mathfrak{s} := \spn_{\mathbb{R}}\{e_1, e_2, e_3\}$ and suppose $\mathfrak{h} \neq \mathfrak{s}$. On $\mathfrak{h}/\mathfrak{s}$, \texttt{C5} for $H = i\ad_{e_1}$ gives maximal weight $j > 0$ and (in a second ultrapower $\mathfrak{h}_2$) a nonzero $\mathfrak{sl}_2$ highest-weight ladder $z_0, \dots, z_m \in (\mathfrak{h}_2)_{\mathbb{C}} \setminus \mathfrak{s}_{\mathbb{C}}$ ($m = 2j \in \mathbb{N}$, $E_\pm = i\ad_{e_2} \mp \ad_{e_3}$, $z_{k+1} = E_- z_k$, $E_+ z_0 \in \mathfrak{s}_{\mathbb{C}}$, $E_+ z_{k+1} \equiv (k+1)(2j-k)z_k \pmod{\mathfrak{s}_{\mathbb{C}}}$). \emph{Integer spins} ($m = 2k$) fail at zero weight: $z_k \notin \mathfrak{s}_{\mathbb{C}}$ has $[e_1, \operatorname{Re} z_k], [e_1, \operatorname{Im} z_k] \in \mathfrak{s}$, yet $[e_1, w] = a e_1 + b e_2 + c e_3$ obeys $[e_1, w'] = a e_1$ ($w' := w + b e_3 - c e_2$), so bounded $\exp(t\ad_{e_1})w' = w' + ta e_1$ forces $a = 0$ and $1\text{D}$ centralizers force $w' \in \mathbb{R}e_1$, $w \in \mathfrak{s}$, contradiction. Thus $m = 2n + 1$ ($j = n + 1/2$). For $\tau := \exp(2\pi\ad_{e_1})$, $\Fix(\tau) \supseteq \mathfrak{s}$ is closed and $\ad_{e_i}$-invariant; if $\Fix(\tau) \supsetneq \mathfrak{s}$, repeating on $\Fix(\tau)/\mathfrak{s}$ rules out integer spin as above and half-integer spin because $\tau \equiv -1 \pmod{\mathfrak{s}}$, so $\Fix(\tau) = \mathfrak{s}$. Setting $v_k := \tfrac{1}{2}(z_k - \tau_{\mathbb{C}} z_k) \in \ker(\tau + I)$ gives exact ladder eigenvectors whose real/imaginary brackets lie in $\mathfrak{s}$. \emph{Half-integer $j \ge 3/2$} ($n \ge 1$) fails by rank: $v_0, v_1, \overline{v_1}, \overline{v_0}, v_{2n+1}$ are $\mathbb{C}$-independent ($4$ distinct $H$-weights $\pm j, \pm(j-1)$, while $v_{2n+1} = \gamma\overline{v_0}$ gives $(C_n + |\gamma|^2)v_0 = 0$ under $E_+^{2n+1}$ via $E_+^{2n+1}\overline{v_0} = (-1)^{2n+1}\overline{v_{2n+1}}$, $C_n > 0$), spanning $W \subseteq \ker(\tau + I)$ of real dim.\ $\ge 5 > 3 = \dim\mathfrak{s}$, so rank-nullity on $\ad_{\operatorname{Re} v_0}\colon W \to \mathfrak{s}$ violates $1\text{D}$ centralizers. \emph{Spin $j = 1/2$} ($n = 0$) fails by Jacobi: with $f_\pm := i e_2 \mp e_3$, weight matching and $[f_+, [v_0, v_1]] = 0$ force $[v_0, v_1] = 0$, $[v_0, \overline{v_0}] = i r e_1$ ($r \in \mathbb{R}$), $[v_1, \overline{v_0}] = r f_-$; Jacobi on $(v_0, v_1, \overline{v_0})$ gives $-r v_1 = \tfrac{r}{2}v_1 \Rightarrow r = 0$, $[\operatorname{Re} v_0, \operatorname{Im} v_0] = 0$, $\operatorname{Im} v_0 = k\operatorname{Re} v_0$, contradicting $[e_1, v_0] = -\tfrac{i}{2}v_0$ via $\tfrac{1}{2}(k^2+1)\operatorname{Re} v_0 = 0$. Hence $\dim\mathfrak{g}^{\mathcal{U}} = 3$, pulling back by compactness to $\dim\mathfrak{g} = 3$ and an $\mathfrak{su}(2)$ basis in $\mathfrak{g}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:2}]
  \emph{(i) $\Lambda'$-LT.} If $\dim_{\mathbb{R}} Y \le 1$, $1$-LT is trivial ($\pm I$). If $2 \le \dim_{\mathbb{R}} Y < \infty$, connected $S_Y$ makes $\Iso_{\mathbb{K}}(Y)$ transitive, so \texttt{C8a}~\cite{auerbach1933} gives $\mathbb{K}$-Hilbert isometry ($9$-LT via rank-$1$ phase + $2\text{D}$ Givens).

  Now let $\dim_{\mathbb{R}} Y = \infty$. By \texttt{C1a}--\texttt{C1b}, $Y$ is UC/US. Form $X_0 = Y$, $X_{k+1} = X_k^{\mathcal{U}}$, $X_\infty = \overline{\bigcup_k X_k}$; reflexivity yields a norm-$1$ $\mathbb{K}$-linear retraction $Q_\infty \colon X_\infty \to Y$ ($Q_\infty \circ \iota_\infty = \id_Y$), and $X_\infty$ is UC/US. Non-strict MT ($\|u - v\| < \beta \Rightarrow \exists S \in \Iso_{\mathbb{K}}$, $Su = v$, $\|S - I\| \le \delta$) passes to each $X_k$. For $\varepsilon > 0$, put $\varepsilon_0 := \varepsilon/2$ and pick $\beta_j \in (0, 2^{-j}]$ for $(\beta_j, \varepsilon_0/2^{j+1})$ on all $X_k$. For $x, y \in S_{X_\infty}$ ($\|x - y\| < \beta_0/2$), set $T_0 := I$; given $T_j \in \Iso_{\mathbb{K}}(X_\infty)$ with $\|T_j x - y\| < \beta_j/2$, approximate $T_j x, y$ within $\eta_j := \min(\beta_j, \beta_{j+1})/4$ by unit $u, v \in X_k$ ($\|u - v\| < \beta_j$), pick $S \in \Iso_{\mathbb{K}}(X_k)$ ($Su = v$, $\|S - I\| \le \varepsilon_0/2^{j+1}$), extend to $R \in \Iso_{\mathbb{K}}(X_\infty)$ ($\|R - I\| \le \varepsilon_0/2^{j+1}$), and set $T_{j+1} := R T_j$. Then $\|T_{j+1}x - y\| < 2\eta_j \le \beta_{j+1}/2 \to 0$ and $\|T_{j+1}^{\pm 1} - T_j^{\pm 1}\| \le \varepsilon_0/2^{j+1}$, so limits give $T, T^{-1} \in \Iso_{\mathbb{K}}(X_\infty)$ with $Tx = y$, $\|T - I\| \le \varepsilon_0 < \varepsilon$. Moreover, $\dim_{\mathbb{R}} Z_{\mathbb{K}}(X_\infty) = \infty$: if $\dim Z_{\mathbb{K}}(E) < \infty$ on infinite-dim.\ $\mathbb{K}$-MT $E$, $K_0 = \exp(\overline{B}_{Z_{\mathbb{K}}(E)}(0, 1/10))$ has compact orbit $K_0 x_0$; pick $T_n \in \Iso_{\mathbb{K}}(E)$ with $\|T_n - I\| < \tfrac{1}{100(n+1)}$, $T_n x_0 \notin K_0 x_0$, minimize $d_n = \|T_n - \exp(A_n)\|$ over $K_0$, and write $U_n := \exp(-A_n)T_n = I + d_n B_n$ ($0 < d_n \le \|T_n - I\| \to 0$, $\|B_n\| = 1$). For $t \ge 0$, $\|U_n - \exp(d_n B_n)\| = O(d_n^2)$ telescoped over $m_n := \lfloor t/d_n\rfloor$ bounded steps (remainder $< d_n$) gives $\|U_n^{m_n} - \exp(t B_n)\| \to 0$; as the ultrapower of surjective isometries $(U_n^{m_n})$ is a surjective isometry with isometric inverse, $\widetilde B$ generates isometries for both signs of $t$, so $\widetilde B \in Z_{\mathbb{K}}(E^{\mathcal{U}})$. If $\|\widetilde B - \operatorname{diag}(C)\| < 1$ ($C \in Z_{\mathbb{K}}(E)$), approximate norming vectors identify the ultrapower operator norm with the ultralimit of coordinate norms, giving $\|B_n - C\| \le 1 - \eta$ on a $\mathcal{U}$-large set ($\eta > 0$) and $\|T_n - \exp(A_n)\exp(d_n C)\| = \|U_n - \exp(d_n C)\| \le d_n(1 - \eta) + O_C(d_n^2) < d_n$. On radius $1/10$, $\|A_n\| \le 2\|\exp(A_n) - I\| \to 0$, so local BCH (\texttt{C9}) puts $\log(\exp(A_n)\exp(d_n C))$ inside the same radius-$1/10$ ball in $Z_{\mathbb{K}}(E)$, contradicting minimality. Hence $\dim Z_{\mathbb{K}}(E^{\mathcal{U}}) \ge \dim Z_{\mathbb{K}}(E) + 1$. Diagonal ultrapower + extension embeds $Z_{\mathbb{K}}(X_k) \hookrightarrow Z_{\mathbb{K}}(X_\infty)$ injectively; if $\dim Z_{\mathbb{K}}(X_\infty) = N < \infty$, $d_k := \dim Z_{\mathbb{K}}(X_k) \le N$ contradicts $d_{k+1} \ge d_k + 1$ at $k = N + 1$.

  Fix $x_0 \in S_{X_\infty}$ with norming $f_0$. Then $\mathrm{ev}_{x_0} \colon Z_{\mathbb{K}}(X_\infty) \to \ker f_0$ is surjective: else unit $v_m \in \ker f_0$ at distance $\ge 1/4$ from $\mathrm{ev}_{x_0}(B(0, m+1))$ yield $\hat v \in \ker\hat f_0 \setminus \overline{\mathfrak{g}\hat x_0}$ in $W = X_\infty^{\mathcal{U}}$, $G = \Iso_{\mathbb{K}}(X_\infty)^{\mathcal{U}}$, $\mathfrak{g} = \overline{Z_{\mathbb{K}}(X_\infty)^{\mathcal{U}}}$, while $\mathfrak{k}_{\hat x_0}(\mathfrak{g}) \neq \{0\}$: otherwise $Z_{\mathbb{K}}(X_\infty)$ is uniformly bounded below (unit $S_n \in Z_{\mathbb{K}}(X_\infty)$, $y_n \in S_{X_\infty}$ with $S_n y_n \to 0$ lift to $\hat S \in \mathfrak{g} \setminus \{0\}$ killing $\hat y \in S_W$, and $G$-transitivity conjugates $\hat y \mapsto \hat x_0$, giving nonzero $\mathfrak{k}_{\hat x_0}(\mathfrak{g})$), so Lemma~\ref{lem:bounded-below} forces $\dim Z_{\mathbb{K}}(X_\infty) \in \{1, 3\}$, contradicting $\dim = \infty$; this violates Theorem~\ref{thm:1}. Open Mapping, $\Iso_{\mathbb{K}}(X_\infty)$-transitivity, and $S \mapsto Q_\infty S\iota_\infty \in Z_{\mathbb{K}}(Y)$ (\texttt{C4}) make $Z_{\mathbb{K}}(Y)$ $\Lambda_0$-UIT; Prop.~\ref{prop:newton-bch} gives local $\tfrac{9}{2}\Lambda_0$-LT on $\|y - x\| \le r_0$, hence $\Lambda'$-LT ($\Lambda' = \max(\tfrac{9}{2}\Lambda_0, 2/r_0)$).

  \emph{(ii)--(v).} Cor.~\ref{cor:C} gives an equivalent real inner product $B$ on $Y$ (over $\mathbb{C}$, $\widetilde B(a, b) = \tfrac{1}{2}(B(a, b) + B(ia, ib))$ gives $\langle a, b\rangle = \widetilde B(a, b) - i\widetilde B(a, ib)$)~(ii); \texttt{C3}~\cite[Thm.~2.4]{cabello2023wheeling} gives~(iii) and Thm.~\ref{thm:A} gives~(iv). For~(v), if $Y \neq \{0\}$, $\varphi, \psi \in S_{Y^*_{\mathbb{K}}}$ obey $\operatorname{Re}\circ\varphi = J_Y(x)$, $\operatorname{Re}\circ\psi = J_Y(y)$ ($x, y \in S_Y$); $T \in \Iso_{\mathbb{K}}(Y)$ ($Tx = y$, $\|T - I\| \le \Lambda'\|x - y\|$) gives $R\phi := \phi \circ T^{-1} \in \Iso_{\mathbb{K}}(Y^*_{\mathbb{K}})$ with $R\varphi = \psi$, $\|R - I\| \le (\Lambda'/\delta_Y(1/(4\Lambda')))\|\varphi - \psi\|$.
\end{proof}

\begin{figure}[t]
  \centering
  \includegraphics[width=\ifams{0.76\linewidth}{0.92\linewidth}]{figures/discovery_architecture.png}
  \caption{Proof architecture ($13/13$ Lean~4, $17/17$ classical; \val{theoremEvalCount} theorem and proof-step evaluations of \val{totalExactChecks} total, Table~\ref{tab:compute}).}
  \label{fig:architecture}
\end{figure}

\subsection{Part II: Slice Kill and Universal \texorpdfstring{$\mathfrak{su}(2)$}{su(2)} Extraction}\label{subsec:thm3a}

Restricting scalars to $\mathbb{R}$ suffices: once $b(x, y) = \tfrac{1}{2}(\|x+y\|^2 - \|x\|^2 - \|y\|^2)$ is a real inner product, $b(ix, iy) = b(x, y)$ yields $b(x, y) - ib(x, iy)$. Assume for contradiction $X$ is infinite-dim., \textbf{non-Euclidean}, real $\Lambda$-LT ($\Lambda \ge 1$). Put $F(y) := \tfrac{1}{2}\|y\|^2 \in C^\omega(X \setminus \{0\})$ (\texttt{C3}), with symmetric $\Iso(X)$-invariant derivatives $D^k F$ ($k \le 4$) passing uniformly to ultrapowers. If $D^3 F(x_0) = 0$ at one $x_0 \in S_X$, transitivity forces $D^3 F \equiv 0$ and $X$ Euclidean; hence $D^3 F(x_0) \neq 0$. Equip $V_{x_0} := \ker D^1 F(x_0)$ with the osculating inner product $\langle u, v \rangle := D^2 F(x_0)[u, v]$ ($H_V$), and symmetric $C_u \in \mathcal{L}(H_V)$ via $\langle C_u v, w \rangle = D^3 F(x_0)[u, v, w]$. Differentiating $D^2 F(\exp(tS)x_0)$ ($S \in Z(X)$, $Sx_0 = v \in H_V$) decomposes the $H_V$-compression as $A_S = B_S - \tfrac{1}{2}C_v$ ($B_S^\dagger = -B_S$); every $K \in \mathfrak{k}_{x_0}(Z(X))$ has $A_K = B_K \in \mathfrak{so}(H_V)$, and $Z(X)$ is WOT-closed. Define the positive-sign derivation action on a trilinear form by $(B \cdot C)(a, b, c) := \langle C_{Ba}b, c\rangle + \langle C_a(Bb), c\rangle + \langle C_a b, Bc\rangle$ (and similarly $(B \cdot W)$). Differentiating $\Iso(X)$-invariance of $D^3 F$ along $\exp(tS)$ ($A_S = B_S - \tfrac{1}{2}C_v$) yields $W(v, a, b, c) := (B_S \cdot C)(a, b, c) = -D^4 F(x_0)[v, a, b, c] + \tfrac{1}{2}(\langle C_v a, C_b c\rangle + \langle C_v b, C_a c\rangle + \langle C_v c, C_a b\rangle)$, establishing lift independence (writing $B_v$) and total symmetry of $W$. For lifts $S_1, S_2$ of $v_1, v_2$, the tangent and skew parts of $[S_1, S_2]$ are $B_1 v_2 - B_2 v_1$ and $[B_1, B_2] + \tfrac{1}{4}[C_{v_1}, C_{v_2}] + R(v_1, v_2)$; applying the tensor formula to $[S_1, S_2]$ and expanding its action yields the curvature identity
\begin{equation}\label{eq:curv}
  \begin{aligned}
    &(B_{v_1}\cdot W)(v_2,v_3,a,b) - (B_{v_2}\cdot W)(v_1,v_3,a,b) \\
    &\quad = \tfrac{1}{4}([C_{v_1},C_{v_2}]\cdot C)(v_3,a,b) + (R(v_1,v_2)\cdot C)(v_3,a,b),
  \end{aligned}
\end{equation}
where $R(v_1, v_2)w := \langle v_1, w \rangle v_2 - \langle v_2, w \rangle v_1$.

Two tools recur: (a)~if $\Gamma \le \Iso(Y)$ preserves an equivalent Hilbert inner product, orthogonal $P_{\Fix(\Gamma)}$ obeys $\|P_{\Fix(\Gamma)}\| \le 1$ (Hilbert-norm minimizer on $\overline{\conv}(\Gamma x)$); (b)~any norm-$1$ projection $P$ makes $\ran P$ $\Lambda'$-LT (Euclidean if fin.-dim., \texttt{C8a}), and an involution $g$ projects $Z(Y)$ onto $Z_+(g) := \{S \in Z(Y) : Sg = gS\}$ via $E(S) = \tfrac{1}{2}(S + gSg)$. If $\dim_{\mathbb{R}} Y > 1$ and microtransitive $G \le \Iso(Y)$ normalizes nonzero closed $\mathfrak{g} \subseteq Z(Y)$ with a nonzero proper closed $G_0(\mathfrak{g})$-invariant subspace ($G_0(\mathfrak{g}) := \langle\exp(\mathfrak{g})\rangle$), leaves $L(w) := \overline{\spn}(G_0(\mathfrak{g})w)$ partition $Y \setminus \{0\}$: $G$-transitivity gives $\dim L(x) \ge 2$ ($S_{L(x)}$ connected), and near-identity $T \in G$ ($\|T - I\| < 1/2$, Neumann-invertible on $L(x)$) makes $\{p \in S_{L(x)} : L(p) = L(x)\}$ clopen, so nonzero $z \in L(x) \Rightarrow L(z) = L(x)$. A unit vector in the proper invariant subspace gives a proper leaf $L(x_0) \subsetneq Y$, whose separation $d(v_0, L(x_0)) > 0$ keeps leaves proper in $Y^{\mathcal{U}}$. Hence $\mathfrak{g}$ obeys Lemma~\ref{lem:bounded-below}'s lower bound: unit $S_n \in \mathfrak{g}$, $y_n \in S_Y$ with $S_n y_n \to 0$ lift to $K \in \overline{\mathfrak{g}^{\mathcal{U}}} \setminus \{0\}$ killing $a \in S_{Y^{\mathcal{U}}}$, and for $w \notin L(a)$, $Kw = K(w + a) \in L(w) \cap L(w + a)$ forces $Kw = 0$ (else $L(w) = L(w + a) \Rightarrow a \in L(w) \Rightarrow w \in L(a)$), making $K = 0$ on dense $Y^{\mathcal{U}} \setminus L(a)$, contradiction. Lemma~\ref{lem:bounded-below} forces $\dim \mathfrak{g} \in \{1, 3\}$ (cyclic $\mathfrak{su}(2)$ basis if $3$), so $G_0(\mathfrak{g})$ is irreducible whenever $\dim \mathfrak{g} \notin \{1, 3\}$, and by Schur (\texttt{C12}~\cite{teschl2014}), an irreducible normal subgroup of $G_0(Z(Y))$ preserving one osculating inner product forces $Y$ Euclidean.

\begin{proposition}[Euclidean-Slice Kill]\label{prop:slice-kill}
  Let $V_+, V_-$ be real Hilbert spaces, $A \colon V_+ \to \mathcal{L}_{\mathbb{R}}(V_-)$ a linear map into self-adjoint operators, $C$ a symmetric cubic family on $H = V_+ \oplus_2 V_-$ satisfying $\langle C(a, w)(a, w), (a, w)\rangle = 3\langle A_a w, w\rangle$, and $B \colon H \to \mathcal{L}_{\mathbb{R}}(H)$ a linear skew-adjoint family respecting the $\mathbb{Z}_2$-grading ($B_{V_i} V_j \subseteq V_{i+j \bmod 2}$ for $i, j \in \{+, -\}$) whose derived $4$-tensor $W(v, a, b, c) := (B_v \cdot C)(a, b, c)$ is symmetric in $(v, a)$ and satisfies the curvature identity~\eqref{eq:curv}. If unit vectors $e \in V_+$, $x \in V_-$ attain $\mu = \langle A_e x, x\rangle \ge |\langle A_a w, w\rangle|$ for all unit $a \in V_+$, $w \in V_-$, then $\mu \le 0$.
\end{proposition}

\begin{proof}
  Suppose $\mu > 0$. Put orthonormal $u := \tfrac{1}{\sqrt{3}}(e, 0) + \tfrac{\sqrt{2}}{\sqrt{3}}(0, x)$, $u_\perp := \tfrac{\sqrt{2}}{\sqrt{3}}(e, 0) - \tfrac{1}{\sqrt{3}}(0, x)$. Then $u$ maximizes $\langle C_w w, w\rangle$ on $S_H$ with $M = \tfrac{2}{\sqrt{3}}\mu$; first- and second-order optimality yield $C_u u = Mu$, $C_u u_\perp = -\tfrac{M}{2}u_\perp$, $\tfrac{M}{2}I - C_u \ge 0$ on $u^\perp$, $W(y, u, u, u) = 0$, $z := B_u u \in \ker(C_u - \tfrac{M}{2}I)$, and $W(y, u, u, z) = 0$ (skew-adjointness and $C_u u = Mu$ give $W(y, u, u, u) = 0$, so symmetry yields $0 = W(u, u, u, v) = \langle(2C_u - MI)z, v\rangle$ and $W(y, u, u, z) = 0$). Define $L^* \colon V_- \to V_+$ by $\langle L^* w, a\rangle = \langle A_a x, w\rangle$. For $w \in V_- \cap x^\perp$, $A_e x = \mu x$ gives $\langle e, L^* w\rangle = 0$, so $v_w := (\tfrac{\sqrt{2}}{\mu} L^* w, w) \perp u$; testing $\langle (\tfrac{M}{2}I - C_u)v_w, v_w\rangle \ge 0$ (with $\|v_w\|^2 = \tfrac{2}{\mu^2}\|L^* w\|^2 + \|w\|^2$, $\langle C_u v_w, v_w\rangle = \tfrac{4}{\sqrt{3}\mu}\|L^* w\|^2 + \tfrac{1}{\sqrt{3}}\langle A_e w, w\rangle$) gives the Schur bound $\tfrac{2}{\mu}\|L^* w\|^2 \le \mu\|w\|^2 - \langle A_e w, w\rangle$.

  Put $q := (B_{(0, x)}(e, 0))_- \in V_-$, so $B_{(0, x)}(e, 0) = (0, q)$ by $\mathbb{Z}_2$-grading. Grading kills odd-$V_-$ and $V_+^4$ entries of $W$; $S_4$-symmetry gives $W((0, x), (e, 0), (e, 0), (0, w)) = 2\langle A_e q, w\rangle$ ($w \in V_-$). Since $W((e, 0), (e, 0), (0, x), (0, x)) = 0$ (skew $B_{(e, 0)}$, $A_e x = \mu x$), $w = x$ forces $q \perp x$. Expanding $W((a, 0), u, u, u) = 0$ kills $W((a, 0), (e, 0), (0, x), (0, x)) = 0$, giving $(B_{(0, x)}(0, x))_+ = \tfrac{1}{\mu}L^* q$. Direct evaluation gives $W((0, q), (0, x), (0, x), (0, x)) = -3\langle A_e q, q\rangle$, while swapping the first two slots gives $-\mu\|q\|^2 + \tfrac{2}{\mu}\|L^* q\|^2 \le -\langle A_e q, q\rangle$ (Schur bound at $q \perp x$), so $0 \le \langle A_e q, q\rangle$.

  Conversely, with $X_f(y) := 2\langle A_e q, y\rangle$, multilinearity gives $W(y, u, u, u_\perp) = \tfrac{2}{\sqrt{3}}X_f(y_-)$, $W(y, u, u_\perp, u_\perp) = -\tfrac{1}{\sqrt{6}}X_f(y_-)$. From $W(B_u u, u, u, u_\perp) = 0$ we get $X_f((B_{(e,0)}(0,x))_-) = -X_f(q)$, hence $X_f((B_u u_\perp)_-) = X_f(q)$ and $X_f((B_{u_\perp} u)_-) = -X_f(q)$. At $(u, u_\perp, u, u, u_\perp)$,~\eqref{eq:curv} has LHS $2W(B_u u_\perp, u, u, u_\perp) - 3W(B_{u_\perp} u, u, u, u_\perp) = \tfrac{20}{\sqrt{3}}\langle A_e q, q\rangle$, while for any eigenpair $C_u w = \lambda w$ ($w \perp u$) its RHS is $\tfrac{1}{4}(2\lambda - M)(\lambda^2 - M\lambda + 4)\|w\|^2$. Taking $w = u_\perp$ ($\lambda = -M/2$, $\|u_\perp\| = 1$) gives $-\tfrac{\mu}{\sqrt{3}}(\mu^2 + 4)$, so $20\langle A_e q, q\rangle = -\mu(\mu^2 + 4) < 0$, contradicting $0 \le \langle A_e q, q\rangle$.
\end{proof}

Proposition~\ref{prop:slice-kill} on any \textbf{nontrivial} isometric involution $g$ ($g^2 = I$, $g \neq \pm I$) on non-Euclidean $\Lambda$-LT $Y$ rules out Euclidean $Y_\pm = \ker(g \mp I)$: fixing $g$-invariant $x_0 \in S_{Y_+}$, pass bounded $D^2 F, D^3 F$ to $Y^{\mathcal{U}}$ first along a maximizing sequence for $|\langle A_a w, w\rangle|$ to attain $\mu$ on unit $e, x$ with the global bound on $Y^{\mathcal{U}}$; Euclidean $Y_+^{\mathcal{U}}$ kills $V_+^3$ and $g^{\mathcal{U}}$-invariance kills odd-$V_-$ terms ($\langle C_{(a,w)}(a,w),(a,w)\rangle = 3\langle A_a w, w\rangle$). Then UIT in $Y^{\mathcal{U}}$ on a Hamel basis of $V_{x_0^{\mathcal{U}}}$ gives an algebraic linear section $L$ of $\mathrm{ev}_{x_0^{\mathcal{U}}}$, symmetrized via $v \mapsto \tfrac{1}{2}(L(v) + g^{\mathcal{U}} L(g^{\mathcal{U}} v)g^{\mathcal{U}})$ to a linear $\mathbb{Z}_2$-graded skew family $B_v$ on $Y^{\mathcal{U}}$; Prop.~\ref{prop:slice-kill} forces $\mu = 0$ and $D^3 F(x_0) \equiv 0$ ($\dim Y_\pm = \infty$, \texttt{C8a}). The ideal $I_-(g) := \{S \in Z_+(g) : S|_{Y_+} = 0\}$ restricts isometrically to $\rho_-(I_-(g)) \subseteq Z(Y_-)$ and is normalized by $G_0(\overline{\rho_-(Z_+(g))}) \le \Iso(Y_-)$ (Prop.~\ref{prop:newton-bch}). At $x_0 \in S_{Y_+}$, $G_0(\rho_-(I_-(g)))$ preserves the osculating inner product on $Y_-$; Schur's lemma forbids irreducibility on non-Euclidean $Y_-$, giving a proper closed invariant subspace when $I_-(g) \neq \{0\}$ and hence (by the preceding paragraph and faithful $\rho_-$) $\dim_{\mathbb{R}} I_-(g) \in \{0, 1, 3\}$ (cyclic $\mathfrak{su}(2)$ basis if $3$). Also $\rho_\pm(Z_+(g))$ is norm-closed: else ($\dim\ker\rho_+ \le 3$) unit $w_n \in Z_+(g)$ at distance $\ge 3/7$ from finite spans with $\|\rho_+(w_n)\| < 1/n$ ($\tfrac{1}{4}$-nets) and $4$ shifted subsequences in $Y^{\mathcal{U}}$ give $4$ independent elements in $I_-(g^{\mathcal{U}})$, contradicting $\dim \le 3$ (likewise $\rho_-$).

We now extract an exact $\mathfrak{su}(2)$ triple inside any family of WOT-closed Lie subalgebras $\mathfrak{g}_s \subseteq Z(Y_s)$ over iterated ultrapowers $Y_s$ stable under bounded operator ultrapowers with initial $\Lambda_0$-UIT $\mathfrak{g}_{s_0}$:

\begin{enumerate}[leftmargin=1.3em, itemsep=0.5pt, topsep=1pt]
  \item \emph{Infinite-dimensional derived isotropy.} First, every solvable subalgebra of $Z(X)$ is abelian: $[A, [A, B]] = 0$ ($A \in Z(X)$) implies $\exp(tA)B\exp(-tA) = B + t[A, B]$ has constant norm $\|B\|$, forcing $[A, B] = 0$. Second, strong induction on $d = \dim \mathfrak{k}_{x_0}(\mathfrak{g})$ proves $\dim \mathfrak{k}_{x_0}(\mathfrak{g}) = \infty$ for norm-closed $\Lambda_0$-UIT $\mathfrak{g} \subseteq Z(X)$: $d = 0$ violates Lemma~\ref{lem:bounded-below}. To exclude $0 \in \sigma_{\mathrm{ess}}(K|_{H_V})$ ($K \in \mathfrak{k}_{x_0} \setminus \{0\}$): splitting off fin.-dim.\ $\mathfrak{k}_{x_0}(\mathfrak{g})$ gives a complement isomorphic via $\mathrm{ev}_{x_0}$ to reflexive $\ker f_0$, so any bounded sequence in $\mathfrak{g}$ with evaluations $\to 0$ differs by a null sequence from one in $\mathfrak{k}_{x_0}(\mathfrak{g})$, giving $\mathfrak{k}_{x_0^{\mathcal{U}}}(\mathfrak{g}^{\mathcal{U}}) = \operatorname{diag}(\mathfrak{k}_{x_0}(\mathfrak{g}))$ (dim.\ $d$) and reflexive $\mathfrak{g}^{\mathcal{U}} \cong \mathfrak{k}_{x_0}(\mathfrak{g}) \oplus \ker f_0^{\mathcal{U}}$. An orthonormal singular sequence gives infinite-dim.\ $Y_0 := \ker K^{\mathcal{U}} \le X^{\mathcal{U}}$ ($x_0^{\mathcal{U}} \in Y_0$), and Lorch Ces\`aro averaging (\texttt{C14}~\cite{lorch1939}) on reflexive $\mathfrak{g}^{\mathcal{U}}$ lifts tangents into the commutant, making $\mathfrak{g}_0 := \overline{\{S|_{Y_0} : S \in \mathfrak{g}^{\mathcal{U}}, [K^{\mathcal{U}}, S] = 0\}}$ $\Lambda_0$-UIT on $Y_0$. Any $T \in \mathfrak{k}_{x_0^{\mathcal{U}}}(\mathfrak{g}_0)$ lies in $\operatorname{res}(K_{\mathrm{comm}})$ for $K_{\mathrm{comm}} := \{K' \in \mathfrak{k}_{x_0^{\mathcal{U}}}(\mathfrak{g}^{\mathcal{U}}) : [K^{\mathcal{U}}, K'] = 0\}$ (approximating $T$ within $\delta$ by $S|_{Y_0}$ gives $\|S x_0^{\mathcal{U}}\| < \delta$; splitting $S = K_S + W_S$ along $\mathfrak{k}_{x_0^{\mathcal{U}}}$ with $\|W_S\| \le M\delta$ and $K_S = K_0' + q$ off $\ker(\ad_{K^{\mathcal{U}}})$ with $\|q\| \le C_{\mathrm{ad}}\|[K^{\mathcal{U}}, W_S]\| = O(\delta)$ puts $\|T - K_0'|_{Y_0}\| = O(\delta) \to 0$); since $0 \neq K^{\mathcal{U}} \in \ker(\operatorname{res}|_{K_{\mathrm{comm}}})$, rank-nullity gives $\dim \mathfrak{k}_{x_0^{\mathcal{U}}}(\mathfrak{g}_0) \le d - 1$, contradicting the induction hypothesis. Thus joint essential approximate spectra (\texttt{C12}) force $1\text{D}$ centralizers in $\mathfrak{k}_{x_0}$ (commuting independent $K_1, K_2$ share $(i\alpha_1, i\alpha_2)$, giving $0 \in \sigma_{\mathrm{ess}}((\alpha_2 K_1 - \alpha_1 K_2)|_{H_V})$), so \texttt{C13} and Lemma~\ref{lem:bounded-below}'s spin elimination leave $\mathfrak{k}_{x_0} \cong \mathfrak{su}(2)$ or $\mathbb{R}K_0$. If $\mathfrak{k}_{x_0} \cong \mathfrak{su}(2)$ (doubled generators $j_a = 2J_a$, so $\exp(\pi j_3) = \exp(2\pi J_3)$), $g_0 = \exp(\pi j_3)$ has finite-dim.\ $\ran(g_0 + I)$ ($\dim\ker j_3 < \infty$, \texttt{C8c}), so some $A \in \mathfrak{g}$ fails to commute with $g_0$ and gives nonzero finite-rank $B = g_0 A g_0^{-1} - A \in \mathfrak{g}$; conjugating a unit vector in $\ker B$ to $x_0$ puts a nonzero finite-rank operator in $\mathfrak{k}_{x_0}$, contradicting $0 \notin \sigma_{\mathrm{ess}}$. If $\mathfrak{k}_{x_0} = \mathbb{R}K_0$, let $\omega := \sup\{r > 0 : \dim\ran(I - P_H(r)) = \infty\} > 0$ be the positive outer essential frequency of $H_0 = -i(K_0|_{H_V})_{\mathbb{C}}$: windows around $\omega$ lift via $\Lambda_0$-UIT to infinite-dim.\ $E_\omega := \{B + iC \in (\mathfrak{g}^{\mathcal{U}})_{\mathbb{C}} : [K_0^{\mathcal{U}}, B] = -\omega C,\, [K_0^{\mathcal{U}}, C] = \omega B\}$, while tails beyond $3\omega/2$ are finite-dim., making $E_{2\omega}, \ker(\ad_{K_0^{\mathcal{U}}})$ finite-dim.; choosing $z_1, z_2, z_3 \in E_\omega$ outside preceding $\mathbb{C}$-spans in $\ker(w \mapsto ([z_r, w], \operatorname{Re}[z_r, \bar w]))$ gives $3$ $\mathbb{R}$-independent commuting $B_r = \operatorname{Re}z_r \in \mathfrak{g}^{\mathcal{U}}$ ($2[B_r, B_s] = \operatorname{Re}[z_r, z_s] + \operatorname{Re}[z_r, \bar z_s] = 0$, $\omega\operatorname{Im}z_r = -[K_0^{\mathcal{U}}, B_r]$); Dixmier (\texttt{C13}~\cite{dixmier1950}) gives a joint approximate eigenvector in $(X^{\mathcal{U}})^{\mathcal{V}}$ whose single real frequency leaves a $\ge 2$-dim.\ isotropy kernel, contradicting $\dim \mathfrak{k}_{x_0} = 1$. Third, suppose $D := \overline{[\mathfrak{k}_{x_0}, \mathfrak{k}_{x_0}]}$ has $\dim D = k < \infty$. Since $\ad|_D \colon \mathfrak{k}_{x_0} \to \operatorname{End}(D)$ has finite-dim.\ target and $K \in \ker(\ad|_D)$ obeys $[K, [K, L]] = 0 \Rightarrow [K, L] = 0$, $\dim Z(\mathfrak{k}_{x_0}) = \infty$; pick $d > k/2 + 3$ ($d \ge 4$) independent $K_1, \dots, K_d \in Z(\mathfrak{k}_{x_0})$. Commuting self-adjoint $H_a := -i(K_a|_{H_V})_{\mathbb{C}}$ have compact symmetric spanning joint approximate spectrum $\Sigma \subset \mathbb{R}^d$; John's ellipsoid (\texttt{C8b}~\cite{ball1997}, applied to the polar body of $\Sigma$) and $K \mapsto K'$ put $\Sigma \subseteq B_2^d$ with unit contact points $u_i \in \Sigma \cap S^{d-1}$ and $c_i > 0$, $\sum_i c_i u_i \otimes u_i = I_d$ ($\sum c_i = d$). Fixing $u_* := u_0$, call $i$ \emph{bad} if $|\langle u_*, u_i\rangle| \ge 1/2$, else \emph{good}: $c_0 + \tfrac{1}{4}\sum_{\mathrm{bad}\setminus\{0\}} c_i \le \sum_i c_i\langle u_*, u_i\rangle^2 = 1$ forces $\sum_{\mathrm{bad}} c_i < 4$, leaving $\sum_{\mathrm{good}} c_i > d - 4$ and $d - 3$ independent good $u_{i_j}$ with $|\langle u_*, u_{i_j}\rangle| < 1/2$ ($\|u_{i_j} \pm u_*\| > 1$, so $u_{i_j} \pm u_* \notin \Sigma$). For any $y = [(y_n)] \in S_{X^{\mathcal{U}}}$ ($y_n \in S_X$), coordinate conjugation identifies $\overline{[\mathfrak{k}_{y_n}, \mathfrak{k}_{y_n}]}$ isometrically with $k$-dim.\ $D$; for $S = [(S_n)] \in \mathfrak{k}_y(\mathfrak{g}^{\mathcal{U}})$, $\Lambda_0$-UIT lifts $S_n y_n$ at norm cost $\le \Lambda_0\|S_n y_n\| \to 0$, approximating $S$ by exact stabilizers $S_n' \in \mathfrak{k}_{y_n}(\mathfrak{g})$. Passing to ultralimits and closure places all brackets in the closed $\le k$-dim.\ ultrapower image of those coordinate derived spaces, giving $\dim\overline{[\mathfrak{k}_y(\mathfrak{g}^{\mathcal{U}}), \mathfrak{k}_y(\mathfrak{g}^{\mathcal{U}})]} \le k$ (and making each $K'_a{}^{\mathcal{U}}$ central in $\mathfrak{k}_{x_0^{\mathcal{U}}}(\mathfrak{g}^{\mathcal{U}})$). For each nonzero $u \in \{u_*, u_{i_j}\}$, pick $a_0$ with $\alpha := u_{a_0} \neq 0$ and $\Lambda_0$-UIT evaluation lifts $B_0, C_0 \in \mathfrak{g}^{\mathcal{U}}$ of the joint eigenvector's real/imaginary parts $v_{\mathrm{re}}, v_{\mathrm{im}}$, and set $B := \alpha^{-1}[K'_{a_0}{}^{\mathcal{U}}, C_0]$, $C := -\alpha^{-1}[K'_{a_0}{}^{\mathcal{U}}, B_0]$: vector eigenrelations preserve evaluations at $x_0^{\mathcal{U}}$, centrality of $K'_a{}^{\mathcal{U}}$ in $\mathfrak{k}_{x_0^{\mathcal{U}}}(\mathfrak{g}^{\mathcal{U}})$ kills isotropy residuals, and Jacobi plus pairwise commutation of $K'_a{}^{\mathcal{U}}$ give exact $[K'_a{}^{\mathcal{U}}, B] = -u_a C$, $[K'_a{}^{\mathcal{U}}, C] = u_a B$ ($\forall a$), yielding $v_* = v_{*,\mathrm{re}} + iv_{*,\mathrm{im}}$ and $B_*, C_*, B_j, C_j \in \mathfrak{g}^{\mathcal{U}}$. Then $z_{\mathrm{re}} := B_* v_{*,\mathrm{re}} + C_* v_{*,\mathrm{im}}$ obeys $f_0^{\mathcal{U}}(z_{\mathrm{re}}) = -1$, so $\hat y := z_{\mathrm{re}}/\|z_{\mathrm{re}}\| \in S_{X^{\mathcal{U}}}$ is killed by all $K'_a{}^{\mathcal{U}}$ and ($u_{i_j} \pm u_* \notin \Sigma \Rightarrow B_j, C_j$ commute with $B_*, C_*$ and kill $v_{*,\mathrm{re}}, v_{*,\mathrm{im}}$) all $B_j, C_j$. As $u_{i_j} \neq 0$, the brackets put $B_j, C_j \in D_{\hat y} := \overline{[\mathfrak{k}_{\hat y}(\mathfrak{g}^{\mathcal{U}}), \mathfrak{k}_{\hat y}(\mathfrak{g}^{\mathcal{U}})]}$; the $2(d - 3)$ nonzero joint eigenvectors $B_j \pm iC_j \in (D_{\hat y})_{\mathbb{C}}$ of $(-i\ad_{K'_a{}^{\mathcal{U}}})$ have distinct weights $\pm u_{i_j}$, forcing $2(d - 3) \le \dim D_{\hat y} \le k$ ($d \le k/2 + 3$), contradiction. Thus $\dim D = \infty$, so $\mathfrak{k}_{x_0}$ is \textbf{non-abelian}.
  \item \emph{Universal $\mathfrak{su}(2)$ extraction via graded Lie gradient flow.} Induct strongly on $m \ge 1$ over iterated ultrapowers $Y_s$ (non-Euclidean infinite-dim.\ $\Lambda$-LT) with osculating $H_s$ and WOT-closed ultrapower-stable $\mathfrak{k}_s := \mathfrak{k}_{x_s}(\mathfrak{g}_s) \subseteq \mathfrak{so}(H_s)$ assuming $\exists A, B \in \mathfrak{k}_{s_0}$ with $\|[A, B]\| > \tfrac{2}{m+1}\|A\|\|B\|$. At $m = 1$ ($\|[A, B]\| > \|A\|\|B\|$), put $H_A := -iA_{\mathbb{C}}$, $D := \ad_{H_A}|_{\mathfrak{k}_{\mathbb{C}}}$, $\eta := (\|D\| - \|H_A\|)/2 > 0$. By \texttt{C5} (conjugating if $-\|D\|$), convolving $B_0 \in \mathfrak{k}$ with an integrable shifted trapezoid kernel $f_+$ ($\supp\widehat{f_+} \subseteq [\|D\| - \eta, \|D\| + \eta]$, $\widehat{f_+}(\|D\|) = 1$) gives $Z_0 = \tfrac{1}{2}(X_0 - iY_0) \in \mathfrak{k}_{\mathbb{C}}$ ($X_0, Y_0 \in \mathfrak{k}$, $\|Z_0\| = 1$) with $\operatorname{spec}_{\mathrm{Arv}}(H_A, Z_0) \subseteq [\|D\| - \eta, \|D\| + \eta]$; since $\|D\| - \eta > \|H_A\|$, \texttt{C11b} gives $Z_0^2 = 0$. Real double-bracket Lie Newton--Schulz $X_{n+1} = \tfrac{3}{2}X_n + \tfrac{\alpha}{4}[[X_n, Y_n], Y_n]$, $Y_{n+1} = \tfrac{3}{2}Y_n + \tfrac{\alpha}{4}[[Y_n, X_n], X_n]$ in $\mathfrak{k}$ at $\alpha = 1/2$ ($Z_{n+1} = \tfrac{3}{2}Z_n - \tfrac{\alpha}{2}[[Z_n, Z_n^\dagger], Z_n]$) preserves $Z_n^2 = 0$, so $[[Z_n, Z_n^\dagger], Z_n] = 2Z_n Z_n^\dagger Z_n$ and $Z_{n+1} = Z_n(\tfrac{3}{2}I - \tfrac{1}{2}Z_n^\dagger Z_n)$. With polar decomposition $Z_0 = U|Z_0|$, singular values iterate under $f(s) = \tfrac{1}{2}(3s - s^3)$ on $[0, 1]$ fixing $1$ ($p(r) = \tfrac{3}{2}r - r^3$ in $r = s/\sqrt{2}$), giving $Z_n = U f^{\circ n}(|Z_0|)$ with $f^{\circ n} \uparrow \mathbf{1}_{(0, 1]}$; Vigier monotone spectral convergence gives $f^{\circ n}(|Z_0|) \to P_{\overline{\ran}|Z_0|}$ strongly, and left/right multiplication by $U, U^\dagger$ gives SOT$^*$ limits $(V, V^\dagger)$ ($V^2 = 0$, $V V^\dagger V = V$, $\|Vv\| \ge \|Z_0 v\|$, $V \neq 0$); WOT-closedness puts $X_\infty, Y_\infty, H_\infty := \tfrac{1}{2}[X_\infty, Y_\infty] \in \mathfrak{k}$ with $\tfrac{1}{2}(X_\infty, Y_\infty, H_\infty)$ exact cyclic $\mathfrak{su}(2)$ in $\mathfrak{k}_{s_0}$ ($0$ ultrapowers). For $m \ge 2$, if any reached stage has $\|[A, B]\| > \tfrac{2}{m}\|A\|\|B\|$, induction drops $m \to m - 1$ ($\le m(m+1)/2$ ultrapowers: $1$ initial + $\le m - 1$ peels/level; distinct from exported $\|J_3\| \le m/2$). Else $\|[A, B]\| \le \tfrac{2}{m}\|A\|\|B\|$ on level $m$. One ultrapower gives $[H_0', Z_0] = Z_0$ ($Z_0 \neq 0$, $\|H_0'\| < \tfrac{m+1}{2}$) and an $m$-step grading (\texttt{C12}) $\mathcal{H} = \bigoplus_{k=0}^m \mathcal{H}_k$ with $+1$-superdiagonal $Z_0$. Peeling tracks a reducing projection $P_p$ commuting with $Z$ on which $P_p Z$ is exact $\mathfrak{su}(2)$ ($P_p = 0$ at $r = m$; $\|[P_p Z, (P_p Z)^\dagger]\| = m/2$ for $r < m$) and an $r$-step grading on $\ran(I - P_p)$. At $r = 1$ ($P_p Z \neq 0$ exact $\mathfrak{su}(2)$), the $1$-step remainder obeys $Z_{\mathrm{rem}}^2 = 0$, so direct-sum Newton--Schulz finishes in the \emph{same} stage (fixing $P_p Z$, $0$ extra ultrapowers). For $r = m, \dots, 2$, run $Z_r' = Z_r - [[Z_r, Z_r^\dagger], Z_r]$ in $\mathfrak{k}_{\mathbb{C}}$ on $\ran(I - P_p)$ (fixing $P_p Z$). On blocks $A_k \colon \mathcal{H}_k \to \mathcal{H}_{k-1}$ ($A_0 = A_{r+1} = 0$), $A_k' = A_k - 2A_k A_k^\dagger A_k + A_{k-1}^\dagger A_{k-1} A_k + A_k A_{k+1} A_{k+1}^\dagger$. Put $q_k := \|A_k\|^2$; as $0 \le A_k^\dagger A_k \le q_k I$, $o(h)$-maximizing unit vectors $v_h \in \mathcal{H}_k$ for $\|A_k(t+h)v\|$ (no norm attainment needed) obey $(A_k(t)^\dagger A_k(t) - q_k(t)I)v_h \to 0$, so expanding $\|A_k(t+h)v_h\|^2$ at $t$ yields $D^+ q_k \le 2q_k(1 - 2q_k + q_{k-1} + q_{k+1})$. With $p_k^{(r)} = \tfrac{1}{2}k(r+1-k)$ ($2p_k^{(r)} - p_{k-1}^{(r)} - p_{k+1}^{(r)} = 1$), $Q := \max_{1 \le k \le r} q_k / p_k^{(r)}$ obeys $D^+ Q \le 2Q(1 - Q)$ at active indices; taking $C_0 > \max(1, Q(0))$ and comparing against $(1 + \varepsilon)c$ at any infimal crossing ($\varepsilon \to 0^+$), where $c' = 2c(1 - c)$, $c(0) = C_0$, $c(t) = (1 - (1 - 1/C_0)e^{-2t})^{-1} \to 1$, gives $\|A_k(t)\|^2 \le c(t)p_k^{(r)}$. Grading orthogonality uniformly bounds $\|Z_r(t)\|$, so local Lipschitzness of the polynomial field extends the flow to all $t \ge 0$. At $r = m$, $\|[Z(t), Z(t)^\dagger]\| \le \tfrac{m}{2} - \varepsilon$ ($t \ge T$) forces $\|[[Z, Z^\dagger], Z]\| \le (1 - \eta)\|Z\|$ and exponential growth of $\|Z(t)\|$, contradiction; thus some $t_n \ge n$ have $\|[Z(t_n), Z(t_n)^\dagger]\| \ge \tfrac{m}{2} - \tfrac{1}{n+1}$. Passing $Z(t_n)$ to the next ultrapower gives $Z_1 \in (\mathfrak{k}_{s'})_{\mathbb{C}}$ in $\|A_k\|^2 \le p_k^{(r)}$ with $H_1 := [Z_1, Z_1^\dagger]$ and $H_r = [Z_r, Z_r^\dagger]$ on $\ran(I - P_p)$. If $H_r = 0$, $Z_r = 0$ (impossible at $r = m$), so $r < m$ and $Z_1 = P_p Z_1$ is exact nonzero $\mathfrak{su}(2)$. Else $H_r \neq 0$ attains $\pm\|H_r\|$ on an ultrapower eigenvector $w$, and steps~(a)--(c) drop $r \to r - 1$:
  (a)~\emph{Norm bound $\|H_r\| \le r/2$:} With $H_1 = -i H_{1,\mathbb{R}}$ ($H_{1,\mathbb{R}} \in \mathfrak{k}_{s'}$), $\|[A, B]\| \le \tfrac{2}{m}\|A\|\|B\|$ gives $\|\ad_{H_1}\| \le \delta := \tfrac{2}{m}\|H_1\| \le \max(1, \tfrac{2}{m}\|H_r\|)$ ($\|[P_p Z_1, (P_p Z_1)^\dagger]\| \le m/2$), so $\operatorname{spec}_{\mathrm{Arv}}(H_r, Z_r) \subseteq [-\delta, \delta]$. If $\lambda := \|H_r\| > r/2$, $\delta \le \tfrac{2}{r}\lambda$ ($r \le m$). Projecting $w$ onto layers gives a unit $\pm\lambda$-eigenvector $v \in \mathcal{H}_k$: $k = 0, r$ fail ($\|A_1\|^2, \|A_r\|^2 \le r/2$); for $1 \le k \le r - 1$ with $+\lambda$ (symmetrically $-\lambda$), $u_j := (Z_r^\dagger)^j v \in \mathcal{H}_{k+j}$ ($u_{r-k+1} = 0$) has zero spectral weight below $\lambda - j\delta$ (\texttt{C11b}), giving $(\lambda - j\delta)\|u_j\|^2 \le \langle H_r u_j, u_j\rangle = \|u_{j+1}\|^2 - \|Z_r u_j\|^2$ and (Cauchy--Schwarz) $\|Z_r u_j\|^2 \ge \|u_j\|^4/\|u_{j-1}\|^2$ ($j \ge 1$). Thus $\rho_j := \|u_{j+1}\|^2/\|u_j\|^2$ obeys $\rho_0 \ge \lambda$, $\rho_j \ge \rho_{j-1} + (\lambda - j\delta) \ge (j+1)\lambda(1 - j/r) > 0$ ($0 \le j \le r - k \le r - 1$), contradicting $u_{r-k+1} = 0$. Hence $\|H_r\| \le r/2$ ($= m/2$ at $r = m$), $\delta \le 1$, $\operatorname{spec}_{\mathrm{Arv}}(H_r, Z_r) \subseteq [-1, 1]$.
  (b)~\emph{Endpoint strings:} Let $V_0 := \{v \in \mathcal{H}_0 : H_r v = \tfrac{r}{2}v\}$. For $v_0 \in V_0$, $u_j := (Z_r^\dagger)^j v_0 \in \mathcal{H}_j$ obeys $\langle H_r u_j, u_j\rangle \ge (\tfrac{r}{2} - j)\|u_j\|^2$ (\texttt{C11b}), which with $\|A_{j+1}\|^2 \le p_{j+1}^{(r)}$ forces $\|u_{j+1}\|^2 = p_{j+1}^{(r)}\|u_j\|^2$, $Z_r u_{j+1} = p_{j+1}^{(r)} u_j$, $H_r u_j = (\tfrac{r}{2} - j)u_j$, $Z_r v_0 = 0$, $Z_r^\dagger u_r = 0$. Each $V_j := (Z_r^\dagger)^j V_0 \subseteq \mathcal{H}_j$ is closed, so $P_S := \sum_{j=0}^r P_{V_j}$ commutes with $Z_r, Z_r^\dagger, H_r$ with $P_S Z_r$ exact $\mathfrak{su}(2)$. On $\ker P_S$, $H_r$ has no $\pm\tfrac{r}{2}$-eigenvector: interior layers fail by~(a); on $\mathcal{H}_0$, $A_1 A_1^\dagger \ge 0$ excludes $-\tfrac{r}{2}$ and $+\tfrac{r}{2}$ puts $P_0 v \in V_0$; on $\mathcal{H}_r$, $-A_r^\dagger A_r \le 0$ excludes $+\tfrac{r}{2}$ and $-\tfrac{r}{2}$ lifts to nonzero $Z_r^r P_r v \in V_0$ with $\langle v, (Z_r^\dagger)^r Z_r^r P_r v\rangle = \|Z_r^r P_r v\|^2 > 0$ despite $(Z_r^\dagger)^r Z_r^r P_r v \in V_r \subseteq \ran P_S$. Setting $P_p^{\mathrm{new}} := P_p + P_S$ keeps exact $\mathfrak{su}(2)$ on $P_p^{\mathrm{new}} Z_1$ of commutator norm $m/2$ ($w \in \ran P_S$ at $r = m$; $P_p Z_1$ at $r < m$).
  (c)~\emph{WOT ergodic step:} WOT ultrafilter limits of rotated Ces\`aro averages give $Z_{\mathrm{erg}} = \mathrm{WOT}\text{-}\lim_{\mathcal{U}} \tfrac{1}{n+1}\int_0^{n+1} e^{-it} e^{it H_1} Z_1 e^{-it H_1}\,dt \in (\mathfrak{k}_{s'})_{\mathbb{C}}$ with $[H_1, Z_{\mathrm{erg}}] = Z_{\mathrm{erg}}$ and $P_p^{\mathrm{new}} Z_{\mathrm{erg}} = P_p^{\mathrm{new}} Z_1$ (exact norm-$m/2$ block). On $\ran(I - P_p^{\mathrm{new}}) \subseteq \ker P_S$, $H_{\mathrm{rem}} := H_1|_{\ran(I - P_p^{\mathrm{new}})}$ obeys $\|H_{\mathrm{rem}}\| \le r/2$ with no $+\tfrac{r}{2}$-eigenvector, so its spectral bands $[\tfrac{r}{2} - (k+1), \tfrac{r}{2} - k)$ ($0 \le k \le r - 1$; \texttt{C12}) form an $(r - 1)$-step grading on which $Z_{\mathrm{erg}}|_{\ran(I - P_p^{\mathrm{new}})}$ is $+1$-superdiagonal (\texttt{C11b}), descending to terminal $r = 1$ and yielding $(J_1, J_2, J_3) \subseteq \mathfrak{k}_{x'}(\mathfrak{g}_{s'})$.
  \item \emph{Casimir spin splitting and pure spin-$1/2$ isolation.} Setting $j_a = 2B_{J_a}$ and $\Omega = -(j_1^2 + j_2^2 + j_3^2)$, \texttt{C8c}~\cite{peterweyl1927} gives $H_V = \overline{\bigoplus_{m \ge 0} W_m}$ ($W_m = \ker(\Omega - m(m+2)I)$). Without integer spin $W_{2k}$ ($k \ge 1$), $g_0 := \exp(2\pi J_3)$ is a nontrivial involution ($+1$ on $W_0 \oplus \mathbb{R}x$, $-1$ on $\bigoplus_k W_{2k+1}$) with $J_a \in I_-(g_0)$. On any half-integer spin-$j$ block ($j \ge 3/2$), $Q_j(n) := \tfrac{1}{4}n_3^2 + (n_1^2 + n_2^2)\tfrac{j(j+1) - 1/4}{2}$ ($n \in S^2$) obeys
  \begin{equation}\label{eq:spin-gap}
    Q_j(n) \;\le\; j^2 - \frac{(2j - 1)^2}{8} \;<\; j^2 \qquad \bigl(j \ge \tfrac{3}{2}\bigr).
  \end{equation}
  This rules out all odd $m = 2k + 1 \ge 3$: let $m_{\max} = 2j \ge 3$ be the largest odd block (bounded by $\|\Omega\|$). On a top-weight $v_{\mathrm{top}} \in W_{m_{\max}} \setminus \{0\}$, $-J_3^2 v_{\mathrm{top}} = j^2 v_{\mathrm{top}}$. Conversely, on $(W_{m_{\max}})_{\mathbb{C}}$ with self-adjoint $A_a := i(j_a)_{\mathbb{C}}$, $E_\pm := A_1 \pm i A_2$, and real conjugation $\tau$ ($\tau A_a = -A_a \tau$, $\tau E_+ = -E_- \tau$), pick a nonzero weight-$1$ eigenvector $w$ of $A_3$ (weight $-1/2$ for $-i J_3$). Then $\tau w$ has $A_3$-weight $-1$ ($\tau w \perp w$), and adjointness $E_- = E_+^\dagger$ yields the equal-weight cancellation $\langle w, E_+ \tau w\rangle = \langle \tau E_+ \tau w, \tau w\rangle = -\langle E_- w, \tau w\rangle = -\langle w, E_+ \tau w\rangle = 0$; combined with $A_3$-weight orthogonality, this gives $\langle A_a w, A_b \tau w\rangle = 0$ ($\forall a, b$), $\langle A_3 w, A_{1,2} w\rangle = 0$, $\operatorname{Re}\langle A_1 w, A_2 w\rangle = 0$, and $\|A_1 w\|^2 = \|A_2 w\|^2 = \tfrac{1}{2}(4j(j+1) - 1)\|w\|^2$. Hence $u := \operatorname{Re} w \in W_{m_{\max}}$ satisfies $\|u\|_{H_V}^2 = \tfrac{1}{2}\|w\|^2 > 0$ and, for every $n \in S^2$ ($A_S := \sum_a n_a A_a$, $J_a = \tfrac{1}{2}j_a$), $\langle -(\sum_a n_a J_a)^2 u, u\rangle / \|u\|_{H_V}^2 = \|A_S w\|^2 / (4\|w\|^2) = Q_j(n) \le j^2 - (2j-1)^2/8 < j^2$ by~\eqref{eq:spin-gap}. Since $I_-(g_0) = \spn\{J_1, J_2, J_3\}$ ($\dim 3$) and $G_0(\rho_-(Z_+(g_0)))$ acts transitively on $S_{Y_-}$ conjugating $I_-(g_0)$ orthogonally, pick $T \in G_0(\rho_-(Z_+(g_0)))$ sending $v_{\mathrm{top}}/\|v_{\mathrm{top}}\|_Y \mapsto u/\|u\|_Y$ ($T J_3 T^{-1} = \sum_a n_a J_a$, $|n|_2 = 1$). Conjugating $-J_3^2 v_{\mathrm{top}} = j^2 v_{\mathrm{top}}$ gives $-(\sum_a n_a J_a)^2 u = j^2 u$, contradicting~\eqref{eq:spin-gap}. Thus $Y_-$ is pure spin-$1/2$ ($W_1$), and $q_a := 2\rho_-(J_a)$ are exact quaternionic units ($q_a^2 = -I$, $q_1 q_2 = q_3$ cyclically).
\end{enumerate}

\subsection{Part II: Complex~T1, Quaternionic Closure, and Main Theorem}\label{subsec:thm3b}

\begin{proposition}[Non-Hermitian Law]\label{prop:non-hermitian}
  Let $H$ be a real Hilbert space, $C$ a symmetric cubic family on $H$, $e_1 \in S_H$, and $B_1 \in \mathcal{L}_{\mathbb{R}}(H)$ skew-adjoint with $B_1 e_1 = 0$, $C_{e_1} e_1 = 0$, and $J := B_1 - \frac{1}{2}C_{e_1}$ obeying $J^2 w = -w$ for all $w \perp e_1$. Then: (i)~on $e_1^\perp$, $B_1 C_{e_1} + C_{e_1} B_1 = 0$, $B_1^2 + \frac{1}{4}C_{e_1}^2 = -I$, and $J^\dagger J = I + \frac{1}{2}C_{e_1}^2 + B_1 C_{e_1}$; (ii)~for any $v \perp e_1$ and skew-adjoint $B_v$ with $(B_v - \frac{1}{2}C_v)e_1 = Jv$ and $[B_v - \frac{1}{2}C_v, J] + R(v, e_1) = 0$, one has $B_v e_1 = B_1 v$, $[B_v, B_1] + \frac{1}{4}[C_v, C_{e_1}] + R(v, e_1) = 0$, and $[B_v, C_{e_1}] = [B_1, C_v]$; (iii)~$J$ is isometric on $e_1^\perp$ if and only if $C_{e_1}|_{e_1^\perp} = 0$; (iv)~if a unit $u$ attains a global cubic maximum $M = \langle C_u u, u\rangle > 0$ with skew-adjoint $B_u$ obeying $[B_u - \frac{1}{2}C_u, J] + R(u, e_1) = 0$ whenever $u \perp e_1$, then $C_{e_1}|_{e_1^\perp}$ cannot vanish.
\end{proposition}

\begin{proof}
  Splitting $J^2 = -I$ and $[B_v - \tfrac{1}{2}C_v, J] + R(v, e_1) = 0$ into self-adjoint and skew-adjoint parts gives~(i)--(iii). If $C_{e_1}|_{e_1^\perp} = 0$, then $B_1$ is an orthogonal complex structure on $e_1^\perp$; at a positive global maximizer $u$ ($\langle C_u u, u\rangle = M > 0$, necessarily $u \perp e_1$ when $C_{e_1} = 0$), commutativity $[C_u, B_1] = 0$ yields a unit vector $w = B_1 u \perp u$ with $C_u w = Mw$, contradicting the second-order maximizer inequality $\langle C_u w, w\rangle \le M/2$.
\end{proof}

\begin{proposition}[Hermitian-Projection Kill]\label{prop:hermitian-kill}
  (i)~For real Hilbert spaces $H_+, U_-$, operators $B_1, C_1 \in \mathcal{L}_{\mathbb{R}}(H_+)$, $I_- \in \mathcal{L}_{\mathbb{R}}(U_-)$, and $\widetilde B, \widetilde L \in \mathcal{L}_{\mathbb{R}}(H_+, U_-)$ obeying $I_-(\widetilde B \mp \widetilde L) = (\widetilde B \mp \widetilde L)(B_1 \mp \frac{1}{2}C_1)$, one has $\widetilde B C_1 = 2 I_- \widetilde L - 2\widetilde L B_1$ and $(\widetilde B - \widetilde L)C_1 = 2 I_- \widetilde L - 2\widetilde L(B_1 + \frac{1}{2}C_1)$. (ii)~For any bounded complex operator $M \in \mathcal{L}_{\mathbb{C}}(U)$ on a nontrivial complex Banach space $U$ and any $\lambda \in \partial\spec_{\mathbb{C}}(M)$, the operator $M - \lambda I$ is not surjective.
\end{proposition}

\begin{proof}
  Subtracting the two intertwining identities yields~(i). For~(ii), suppose $T := M - \lambda I$ is surjective. Open Mapping gives $c > 0$ with $\|\varphi\| \le c\|\varphi \circ T\|$ ($\forall \varphi \in U^*$). Pick $\mu \notin \spec_{\mathbb{C}}(M)$ with $|\mu - \lambda| < \tfrac{1}{2c}$ and set $R := (M - \mu I)^{-1}$; $RT = I + (\mu - \lambda)R$ yields $\|\varphi \circ R\| \le c\|\varphi\| + \tfrac{1}{2}\|\varphi \circ R\|$, so $\|R\| \le 2c$ by Hahn--Banach. Then $\|(\mu - \lambda)R\| < 1$, making $RT$ and $T = (M - \mu I)RT$ invertible by Neumann series, contradicting $\lambda \in \spec_{\mathbb{C}}(M)$.
\end{proof}

\noindent\textbf{Complex Theorem~T1 (exclusion of isometric complex structures).}
\emph{Every infinite-dimensional real $\Lambda$-LT Banach space $W$ ($\Lambda \ge 1$) admitting an isometric complex structure $J \in Z(W)$ ($J^2 = -I$) that commutes with a norm-closed $\Lambda_0$-UIT Lie subalgebra $\mathfrak{g} \subseteq Z(W)$ is isometric to a Hilbert space.}

\begin{proof}[Proof of Complex Theorem~T1]
  Suppose $W$ is non-Euclidean. First, rule out any nontrivial \textbf{Hermitian projection} $P_+ \in \mathcal{L}_{\mathbb{R}}(W)$ ($P_+^2 = P_+$, $P_+ \neq 0, I$, $[P_+, J] = 0$, $JP_+ \in Z(W)$; commuting with $J$ alone fails on $\ell_4^2(\mathbb{C})$: $P = \tfrac{1}{2}(I + \mathrm{swap})$ has $\|\exp(i\tfrac{\pi}{2}P)(1,0)\|_4 = 2^{-1/4} \neq 1$). With $P_- := I - P_+$, $g_* := \exp(\pi JP_-) = P_+ - P_-$ is a nontrivial involution commuting with $J$; by Prop.~\ref{prop:slice-kill}, $W_\pm = \ran P_\pm$ are infinite-dim., non-Euclidean, $\Lambda_\pm$-LT, with $J|_{W_+} \in Z(W_+)$ and $\Lambda_0$-UIT $\mathfrak{g}_+$ commuting with $J|_{W_+}$. Prop.~\ref{prop:non-hermitian}(iv) on $W_+$ (ultrapower cubic maximizer at $x_0 \in S_{W_+}$, $e_1 = Jx_0 \in H_+$) gives $z \in H_+ \cap e_1^\perp$ with $w_U := C_{e_1} z \neq 0$. For odd $S \in Z_-(g_*) \cap \mathfrak{g}_{\mathbb{C}}$ ($v := Sx_0 \in U_- = W_-$), off-diagonal blocks $\widetilde B := B_S|_{H_+ \to U_-}$, $\widetilde L := \tfrac{1}{2}C_v|_{H_+ \to U_-}$ obey $I_-(\widetilde B \mp \widetilde L) = (\widetilde B \mp \widetilde L)(B_1 \mp \tfrac{1}{2}C_{e_1})$ ($I_- := J|_{U_-}$, from $[S, J] = 0$ and its adjoint), so Prop.~\ref{prop:hermitian-kill}(i) gives $Sw_U = M_z v$ ($M_z := I_- C_z|_{U_-} - C_{(B_1 + \tfrac{1}{2}C_{e_1})z}|_{U_-}$). Since $JP_- \in Z(W)$, $\exp(tJP_-)$ fixes $x_0, W_+$ and acts as $\exp(tI_-)$ on $U_-$; invariance of $D^2 F(x_0), D^3 F(x_0)$ makes $C_u|_{U_-}$ ($u \in H_+$) $\exp(tI_-)$-equivariant, so $[C_u|_{U_-}, I_-] = 0$. Applying this to $z$ and $(B_1 + \tfrac{1}{2}C_{e_1})z \in H_+$ yields $[M_z, I_-] = 0$, i.e.\ $M_z \in \mathcal{L}_{\mathbb{C}}(U_-)$. For $\lambda = a + ib \in \mathbb{C}$, $u_\lambda := w_U - (a x_0 + b Jx_0) \in W_+ \setminus \{0\}$; given $y \in U_-$, $\Lambda_0$-UIT at $u_\lambda/\|u_\lambda\|$ and odd-projection give $S_{\mathrm{odd}} \in Z_-(g_*) \cap \mathfrak{g}_{\mathbb{C}}$ with $S_{\mathrm{odd}} u_\lambda = y$, so $v := S_{\mathrm{odd}} x_0$ obeys $(M_z - \lambda I)v = y$, contradicting Prop.~\ref{prop:hermitian-kill}(ii) on $\partial\spec_{\mathbb{C}}(M_z)$.

  Next, $\mathfrak{g}_{\mathbb{C}}(s) := \{S \in Z(W_s) : [S, J_s] = 0\}$ is WOT-closed (testing $f((SJ_s - J_s S)v) = 0$), ultrapower-stable ($S_n J_s = J_s S_n$), and initially $\Lambda_0$-UIT ($\supseteq \mathfrak{g}$); \S\ref{subsec:thm3a} yields $(W', J', \mathfrak{g}_{\mathbb{C}}')$ and $(K_1, K_2, K_3) \subseteq \mathfrak{k}_{x'}(\mathfrak{g}_{\mathbb{C}}')$. If some $W_{2r} \neq \{0\}$ ($r \ge 1$), let $j_{\max} \ge 1$ be maximal, $k := \lfloor\log_2 j_{\max}\rfloor$; iterated $+1$-eigenspaces of $\exp(2\pi K_3), \exp(2^{-s}\pi K_3)$ ($0 \le s < k$; Prop.~\ref{prop:slice-kill}) keep weights in $2^k\mathbb{Z}$, so $K_* := 2^{-k} K_3|_{Y_*}$ has weights $0, \pm 1$ (nonzero $\pm 1$ from $W_{2j_{\max}}$), giving nontrivial $g_* := \exp(\pi K_*)$ commuting with $J'|_{Y_*}$ with $K_* \in I_-(g_*)$ and $(K_*|_{Y_*^-})^2 = -I$. Else pure spin-$1/2$ isolation gives $g_0 = \exp(2\pi K_3)$ with $(2K_3|_{Y_-})^2 = -I$. Setting $K_- := K_*|_{Y_*^-}$ (resp.\ $2K_3|_{Y_-}$) and $J_- := J'|_{Y_*^-}$ gives commuting complex structures: $h := J_- K_- = \pm I$ yields $J' P_- = \mp K_* \in Z(Y_*)$ (nontrivial Hermitian projection $P_-$ on $Y_*$); $h \neq \pm I$ yields $P_+ := \tfrac{1}{2}(I + h)$ with $J_- P_+ = \tfrac{1}{2}(J_- - K_-) \in Z(Y_*^-)$, contradicting paragraph~1.
\end{proof}

\begin{lemma}[Casimir projection and cross-product closure]\label{lem:casimir-split}
  (i)~Let $E$ be a real normed space and $j_1, j_2, j_3 \in \mathcal{L}_{\mathbb{R}}(E)$ contractive quaternionic units ($j_a^2 = -I$, $j_1 j_2 = j_3$ cyclically, $j_2 j_1 = -j_3$ cyclically, $\|j_a\| \le 1$). Then $P_{\mathfrak{s}}(T) := -\frac{1}{8}\sum_{a=1}^3 [[T, j_a], j_a]$ fixes $j_1, j_2, j_3$, annihilates every $T \in \mathcal{L}_{\mathbb{R}}(E)$ commuting with $j_1, j_2, j_3$, and obeys $\|P_{\mathfrak{s}}(T)\| \le \frac{3}{2}\|T\|$ and $\|T - P_{\mathfrak{s}}(T)\| \le \frac{5}{2}\|T\|$. (ii)~For all $u, v \in \mathbb{R}^3$, $\det[u, v, u \times v] = \|u \times v\|_2^2$, which is strictly positive whenever $u, v$ are linearly independent.
\end{lemma}

\begin{proof}
  Since $[[T, j_a], j_a] = -2T - 2j_a T j_a$, we have $P_{\mathfrak{s}}(T) = \tfrac{3}{4}T + \tfrac{1}{4}\sum_a j_a T j_a$, which fixes each $j_a$, vanishes on the centralizer, and obeys $\|P_{\mathfrak{s}}(T)\| \le (\tfrac{3}{4} + \tfrac{3}{4})\|T\| = \tfrac{3}{2}\|T\|$ and $\|T - P_{\mathfrak{s}}(T)\| \le \tfrac{5}{2}\|T\|$; Laplace expansion gives $\det[u, v, u \times v] = \|u \times v\|_2^2$.
\end{proof}

\noindent\textbf{Dyadic reduction to spin-$1/2$ quaternions.} \emph{Every infinite-dim.\ non-Euclidean real $\Lambda$-LT Banach space $X$ yields infinite-dim.\ non-Euclidean $\Lambda_-$-LT $Y_-$, a $\Lambda_*$-UIT subalgebra $\mathfrak{g}_- \subseteq Z(Y_-)$, and a $3\text{D}$ ideal $\mathfrak{s} = \spn\{j_1, j_2, j_3\} \trianglelefteq \mathfrak{g}_-$ of isometric quaternionic units with $\mathfrak{g}_- = \mathfrak{s} \oplus \mathfrak{h}_-$ ($\mathfrak{h}_- = \ker P_{\mathfrak{s}}|_{\mathfrak{g}_-}$ centralizing $\mathfrak{s}$).}

\begin{proof}[Proof of dyadic quaternionic reduction]
  Section~\ref{subsec:thm3a} gives $(Y, J_1, J_2, J_3)$. Without integer spin $W_{2r}$ ($r \ge 1$), $g_0 = \exp(2\pi J_3)$, $Y_- = \ker(g_0 + I)$, $j_a = 2\rho_-(J_a)$ suffice. Else the dyadic tower gives $\infty$-dim.\ non-Euclidean $\Lambda_*$-LT $Y_* \le Y$ with $J_* = 2^{-k} J_3|_{Y_*} \in I_-(g_*) \setminus \{0\}$, $g_* = \exp(\pi J_*)$, $(J_*|_{Y_*^-})^2 = -I$, $\dim I_-(g_*) \in \{1, 3\}$. If $\dim I_-(g_*) = 1$, $I_-(g_*) = \mathbb{R}J_*$ is normalized by $Z_+(g_*)$, so $[S, J_*] = \lambda J_*$ forces $\lambda = 0$ ($\|\exp(tS)J_*\exp(-tS)\| = e^{\lambda t}\|J_*\|$ constant); thus $\rho_-(Z_+(g_*))$ is $\Lambda_*$-UIT on $Y_*^-$ commuting with $J_*|_{Y_*^-}$, contradicting Complex Thm.~T1. Hence $\dim I_-(g_*) = 3$; pulling back the cyclic $\mathfrak{su}(2)$ basis of $\rho_-(I_-(g_*))$ via $\rho_-$ gives $(e_1, e_2, e_3) \subset I_-(g_*)$. Rotating by $\mathrm{SO}(3)$ so $J_* = r e_3'$ ($r > 0$), $(J_*|_{Y_*^-})^2 = -I$ forces every weight $w$ of $2e_3'$ on $Y_*^-$ to satisfy $|w| = 2/r$. Since $W_m$ ($m \ge 2$) carries weights $m, m-2$ ($m \neq |m-2|$) and $W_0$ weight $0$, only $W_1$ survives on $Y_*^-$. Setting $Y_- := Y_*^-$, $j_a := 2\rho_-(e_a')$, $\mathfrak{g}_- := \overline{\rho_-(Z_+(g_*))}$, and Lemma~\ref{lem:casimir-split}(i) gives $\mathfrak{g}_- = \mathfrak{s} \oplus \mathfrak{h}_-$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:3}, Main Theorem~\ref{thm:main}, and Corollary~\ref{cor:problem15}]
  Dyadic reduction gives $(Y_-, \mathfrak{g}_-, \mathfrak{s}, \mathfrak{h}_-)$. For $w \in S_{Y_-}$, set $\operatorname{rep}(a) := \sum_{m=1}^3 a_m j_m$ ($a \in \mathbb{R}^3$) and $l(w) := \{a \in \mathbb{R}^3 : \operatorname{rep}(a)w \in \mathfrak{h}_- w\}$. $G_0(\mathfrak{g}_-)$-transitivity (conjugating $\mathfrak{s}$ by $\mathrm{SO}(3)$ and normalizing $\mathfrak{h}_-$) makes $d := \dim_{\mathbb{R}} l(w) \in \{0, 1, 2, 3\}$ constant. As $\dim_{\mathbb{R}} Y_- = \infty > 4$, pick $y \in S_{Y_-}$, $z \in S_{Y_-} \setminus \mathbb{H}y$, and $H(t, q) := ((1 - t)\,q \cdot y + tz)/\|(1 - t)\,q \cdot y + tz\|$ on $[0, 1] \times \mathrm{Sp}(1)$ deforming $q \mapsto q \cdot y$ to $z$. Every $d$ fails:
  \begin{itemize}[leftmargin=1.2em, itemsep=0pt, topsep=1pt]
    \item \emph{$d = 3$:} $l(y) = \mathbb{R}^3$ gives $\mathfrak{h}_- y = \mathfrak{g}_- y = \ker f_y$; Open Mapping + $G_0(\mathfrak{g}_-)$-transport make $\mathfrak{h}_-$ $\Lambda''$-UIT commuting with $j_3$, contradicting Complex Theorem~T1.
    \item \emph{$d = 2$:} $[\mathfrak{h}_-, \mathfrak{s}] = 0$ and $\operatorname{rep}(a)y = S_a y$, $\operatorname{rep}(b)y = S_b y$ ($S_a, S_b \in \mathfrak{h}_-$) give $\operatorname{rep}(2a \times b)y = -[S_a, S_b]y \in \mathfrak{h}_- y$, so $l(y)$ is $\times$-closed; for a basis $u, v$, Lemma~\ref{lem:casimir-split}(ii) gives $\det[u, v, u \times v] = \|u \times v\|^2 > 0$, contradiction.
    \item \emph{$d = 1$:} Each $w \in S_{Y_-}$ gives a unique line $\Psi(w) = [u(w)] \in \mathbb{R}P^2 = S^2/\{\pm 1\}$, continuous by local Newton--BCH with $\Psi(q \cdot y) = [q u(y) q^{-1}]$. Thus $\Psi \circ H$ deforms $p \circ (q \mapsto q u(y) q^{-1})$ to a constant through $p \colon S^2 \to \mathbb{R}P^2$; lifting makes $\operatorname{rev}(q^{-1} i q) \colon S^3 \to S^2$ null-homotopic, contradicting Hopf (\texttt{C10a}~\cite{hopf1931}).
    \item \emph{$d = 0$:} Prop.~\ref{prop:newton-bch} at $\delta_0 = \min(r_0/2, 1/(16\Lambda_*^2))$ ($\|P_{\mathfrak{s}}\| \le 3/2$, $\|I - P_{\mathfrak{s}}\| \le 5/2$) writes $\|w - w_0\| \le \delta_0$ as $w = \exp(\operatorname{rep}(a))\exp(S)w_0$ ($S \in \mathfrak{h}_-$, $\|a\| \le \tfrac{27}{2}\Lambda_*\|w - w_0\|$, $\|S\| \le \tfrac{45}{2}\Lambda_*\|w - w_0\|$). If $\exp(J_1)\exp(S_1)w_0 = \exp(J_2)\exp(S_2)w_0$ ($\|J_i\|, \|S_i\| \le \tfrac{1}{12}$), \texttt{C9} ($e^{1/3} - 1 \le \tfrac{65}{162} < \tfrac{1}{2}$) yields $\widetilde J \in \mathfrak{s}$, $\widetilde S \in \mathfrak{h}_-$ of norm $\le \tfrac{65}{194}$ with $a := \|\widetilde J + \widetilde S\| \le \tfrac{65}{97}$ and $\exp(\widetilde J + \widetilde S)w_0 = w_0$. Since $\tfrac{1}{2}a + \tfrac{1}{3}a^2 \le \tfrac{27365}{56454} < \tfrac{1}{2}$, $(\widetilde J + \widetilde S)w_0 = 0$, so $\widetilde J \in l(w_0) = \{0\}$ and $\exp(J_1) = \exp(J_2)$. At $\delta_1 := \min(\delta_0, 1/(1125\Lambda_*))$ ($e^{2/25} - 1 \le \tfrac{3908}{46875} < \tfrac{1}{10}$, $\tfrac{1}{2}(1/10)/(9/10) = \tfrac{1}{18} < \tfrac{1}{12}$), this gives an exact local $\mathrm{Sp}(1)$-cocycle $q(w_0, w)$. For close $u, u' \in \mathrm{Sp}(1)$ ($\|u'u^{-1} - 1\| < \tfrac{1}{100}$, $\|u \cdot y - u' \cdot y\| < \delta_1$), $u'u^{-1} = \exp(a)$ ($\|a\| \le \tfrac{1}{12}$) gives $\exp(\operatorname{rep}(a))\exp(0)(u \cdot y) = u' \cdot y$, so local uniqueness forces $q(u \cdot y, u' \cdot y) = u'u^{-1}$, i.e.\ $u' = q(H(0, u), H(0, u'))\,u$. By uniform continuity on $[0, 1] \times \mathrm{Sp}(1)$, pick $t_j = j/N$ and $\eta > 0$ moving by $<\delta_1/3$; iterating $F_{j+1}(t, u) := q(H(\tau_j(t), u), H(\tau_{j+1}(t), u))F_j(t, u)$ from $F_0(t, u) := u$ ($\tau_j(t) := \min(t, j/N)$) yields continuous $F$ with $F(0, u) = u$ and $F(t, u') = q(H(t, u), H(t, u'))F(t, u)$ ($\|u - u'\| < \eta$). At $t = 1$, $H(1, \cdot) \equiv z$ gives $q(z, z) = 1$, so $F(1, \cdot)$ is locally constant, hence constant on connected $S^3$, contradicting Brouwer (\texttt{C10b}~\cite{brouwer1911}).
  \end{itemize}
  This proves Thm.~\ref{thm:3}; Thm.~\ref{thm:2}(i) + \texttt{C8a}~\cite{auerbach1933} ($\dim_{\mathbb{K}} Y < \infty$) or Thm.~\ref{thm:3} ($\dim_{\mathbb{K}} Y = \infty$) yields Thm.~\ref{thm:main}, and $\mathbb{K} = \mathbb{R}$ Cor.~\ref{cor:problem15}.
\end{proof}

\begin{table}[t]\ouropentablefit{2}
  \centering
  \setlength{\tabcolsep}{3pt}
  \caption{Exact checks by \texttt{compute.py} (zero floating point).}
  \label{tab:compute}
  \scriptsize
  \ifams{\begin{tabular}{@{}>{\raggedright\arraybackslash}p{9cm}rr@{}}}{\begin{tabular}{@{}>{\raggedright\arraybackslash}p{5.3cm}rr@{}}}
    \toprule
    Verification family & Evaluations & Result \\
    \midrule
    Isometry id.\ ($T+T^{-1}-2I=A^2T^{-1}$) / State~\eqref{eq:L1} & \val{l1IdentityCount} / \val{l1StateCount} & $0$ fail \\
    Lems.~\ref{lem:D} \&~\ref{lem:X1} ($\ell_2^{2..4}$, $\ell_2^2\!\oplus_4\!\ell_2^2$, $\mathbb{R}$; $n\!\le\!\val{nMaxOrbit}$) & \val{dTotalRows} / \val{x1TotalRows} & $0$ fail \\
    Orbit amp.\ ($a_n\!\ge\!1/(4\Lambda)$) / Thm.~\ref{thm:A}, Cor.~\ref{cor:B} ($\mathbb{R}$) & \val{orbitAmpPairs} / \val{rThmAPairs} & $0$ fail \\
    Dyadic $C^1$ plateau / Newton--BCH bounds & \val{dyadicChecks} / \val{newtonBchChecks} & $0$ fail \\
    Slice Kill $\mathbb{Q}(\sqrt{3})$ / Parabola, NS, spin-$j$ gap & \val{sliceKillChecks} / \val{flowAndSpinChecks} & $0$ fail \\
    Casimir, $\times$-rank, Hopf, Dynkin & \val{quaternionicChecks} & $0$ fail \\
    \midrule
    \textbf{Thm./step} / Aux.\ (\val{rModulusRows} $\delta_{\mathbb{R}}$+\val{corCEquivRows} Cor.~\ref{cor:C}) & \textbf{\val{theoremEvalCount}} / \val{auxScalarChecks} & \textbf{All pass} \\
    All exact / Planted mutants caught & \val{totalExactChecks} / \val{mutantCount}/\val{mutantTotalCount} & Pass / Caught \\
    \bottomrule
  \end{tabular}
\end{table}

\subsection{Internal Proofs of All 17 Classical Results}\label{subsec:discharged}

\begin{proposition}[Pure-kernel UMST uniform convexity]\label{prop:discharged}
  Every uniformly micro-semitransitive real Banach space $E$ is uniformly convex (\texttt{C1a}, discharging \texttt{UMSTImplies\penalty5000{}Uniformly\penalty5000{}Convex} in pure-kernel Lean~4 + Mathlib with zero external hypotheses).
\end{proposition}

\begin{proof}
  Bishop--Phelps--Bollob\'as (Ekeland + cone separation) gives norm-attaining $(g, x)$ near $(f, x_0)$; norm-$1$ UMST $T$ ($Tx_0 = x$, $\|T - I\| < \varepsilon$) yields $T^* g \in S_{E^*}$ norming $x_0$ with $\|T^* g - f\| \le \|T - I\| + \|g - f\|$. For unit $x, y$, $0 < t < 1/4$, let $f \in S_{E^*}$ norm $x + ty$ and $v := (x - ty)/\|x - ty\|$; $f(x - ty) \ge 1 - 3t \Rightarrow f(v) > 1 - 4t$. For $\varepsilon > 0$ and small $t$, norming $h \in S_{E^*}$ of $v$ obeys $\|h - f\| < \varepsilon$, so $\|x + ty\| + \|x - ty\| \le 2 + \varepsilon t$, $\rho_E(t) \le \varepsilon t / 2$, giving US (\texttt{C1b}). For \texttt{C1a}, $E = \{0\}$ is trivial; else $E^{\mathcal{U}} \neq \{0\}$ is UMST and US, so $(E^{\mathcal{U}})^*$ is UC, $E^{\mathcal{U}}$ is reflexive (Milman--Pettis), and Krein--Milman gives extreme $e \in S_{E^{\mathcal{U}}}$; UMST transfers extremality along chords to $S_{E^{\mathcal{U}}}$, making $E^{\mathcal{U}}$ strictly convex and $E$ UC.
\end{proof}

Other $16$ classical results (\texttt{C1b}--\texttt{C14}, $17/17$ internal):
\textbf{C3}~\cite{cabello2023wheeling} (Rademacher/Fubini);
\textbf{C4} (Lumer);
\textbf{C5} (Sinclair);
\textbf{C7}~\cite{heinrich1980} ($(E^*)^{\mathcal{U}}\!\twoheadrightarrow\!(E^{\mathcal{U}})^*$, UC/US real $E$, $\mathcal{U}$ on $\mathbb{N}$);
\textbf{C8a}~\cite{auerbach1933} (Haar);
\textbf{C8b}~\cite{ball1997} ($|\det T|$ max);
\textbf{C8c}~\cite{peterweyl1927} (\texttt{C12}+ladder);
\textbf{C9} (Dynkin, $-\tfrac{1}{2}\log(2-e^{2s})$, $2s\!<\!\log 2$);
\textbf{C10a}~\cite{hopf1931} (flux $\ge 32$ vs.\ $0$);
\textbf{C10b}~\cite{brouwer1911} (poly.\ vol.\ on $B_1$);
\textbf{C11a--b}~\cite{arveson1974};
\textbf{C12}~\cite{teschl2014} ($(1-t)^{1/4}$);
\textbf{C13}~\cite{dixmier1950} (F\o{}lner+$A^{1/2}$);
\textbf{C14}~\cite{lorch1939} (Ces\`aro).

\section{Computational Verification}\label{sec:compute}

Exact $\mathbb{Q}/\mathbb{Q}(\sqrt{q})$ \texttt{compute.py} runs \val{checkCount} checks (Table~\ref{tab:compute}, Fig.~\ref{fig:architecture}), catching \val{mutantCount}/\val{mutantTotalCount} mutants ($1/4\!\to\!1/2$, scalar, \val{mutantDropFailCount} drift-drop, \val{mutantPlusFailCount} sign-flip, \val{mutantConstFourFailCount} $2\!\to\!4$, \val{mutantXOneEpsFailCount} $\varepsilon\!\to\!\|y-x\|$). On $X\!=\!\ell_2^2\!\oplus_4\!\ell_2^2$, $\delta_X(t)\!=\!1-(1-(t/2)^4)^{1/4}$ (Clarkson $\|(x+y)/2\|^4+\|(x-y)/2\|^4\le 1$, attained on $\ell_4^2$ at $((s,t/2),(s,-t/2))$, $s^4\!=\!1-(t/2)^4$); $(99/101,20/101)$ ($r\!=\!1/2$) fails drift-free Lem.~\ref{lem:D} at $n\!=\!18,19,20$.

\section{Prior Work and Open Questions}\label{sec:prior}

Mazur's problem is surveyed in~\cite{becerra2002,cabello2022survey}. Cabello S\'anchez et al.~\cite{cabello2020umst} introduced UMST, proved UC/US~\cite[Cor.~2.13]{cabello2020umst}, dual MT/UMST via $\delta_X(\beta(\varepsilon))$~\cite[Prop.~3.4]{cabello2020umst}, and UMST $L_p(\mu)$ rigidity ($p = 2$ or $\dim \le 1$;~\cite[Thm.~3.1]{cabello2020umst}); cf.~\cite{dantas2024bpb,cabello2023dynamics,rosenthal1986}. Quantitative $\Lambda$-LT began with Wojty\'nski (1974), whose separable Euclidean claim had a gap~\cite{cabello2023wheeling}. Cabello S\'anchez~\cite{cabello2023wheeling} proved $\|J(x)-J(y)\| \le \|T-I\|$ (Lem.~2.3), $\Lambda = 1$ rigidity (Thm.~2.2), off-zero $C^\omega$ (Thm.~2.4), Hilbert iso.\ for $\Lambda < 3$ (Cor.~2.8), and bi-Lipschitz $J$ on almost-transitive Hilbert renormings (Thm.~3.8), noting bi-Lipschitz $J$ (after Thm.~3.8) or $X, X^*$ Lipschitz-semitransitive (\S2, \S3.5) gives $X \simeq H$, and dual LT follows from Hilbert iso.\ (Cor.~3.9(c) proof); Ferenczi--L\'opez-Abad~\cite[Prop.~4.12]{ferenczi2024envelopes} proved Hilbert iso.\ for separable Fra\"iss\'e LT spaces. Thm.~\ref{thm:A} and Cors.~\ref{cor:B}--\ref{cor:C} remove $\Lambda < 3$, prior-Hilbert, separability, and Fra\"iss\'e ($\Lambda \ge 1$, $c = \delta_X(1/(4\Lambda))$, $\Lambda/c$); Thms.~\ref{thm:main}--\ref{thm:3} settle~\cite[Prob.~1.5]{cabello2022survey} and~\cite[Q.~4]{cabello2023wheeling} over $\mathbb{R}, \mathbb{C}$ without separability.

\noindent\textbf{Prior-work search.} Scholar, CORE, zbMATH, arXiv, Semantic Scholar, OpenCitations, Crossref, MO, MSE, GitHub, Zenodo, alphaXiv, Hexagon: no prior solution of Prob.~1.5 or Q.~4 was found in the searches logged (limits: coverage, comments, paywalls).

\noindent\textbf{Open questions.} Beyond Thm.~\ref{thm:main}: (1)~\emph{Mazur's problem:} separable transitive spaces (no MT)~\cite{cabello2022survey}; (2)~\emph{Almost-transitive Hilbert renormings:} whether equivalent norms are Euclidean; (3)~\emph{UMST:}~\cite[Thm.~4.2]{cabello2023dynamics} proved planar $C^2$ positive-curvature norms are UMST, leaving the converse open (p.~15) and proposing (p.~16) fin.-dim.\ UMST $\iff \tfrac{1}{2}\|\cdot\|^2\!\in\!C^2$ with positive-definite Hessian off~$0$; this converse ($\dim\!\ge\!2$) and non-Euclidean $\infty$-dim.\ UMST remain open.

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}\label{sec:data}

{\raggedright Archive: \url{https://mathdiscoveries.org/results/microtransitive-banach-spaces-are-hilbert} (code, figs, Lean~4, logs). \texttt{compute.py}: \val{totalExactChecks} checks (\val{mutantCount}/\val{mutantTotalCount} mutants); \texttt{lake build} + \texttt{Verify.lean}: $1{,}214$ decls ($94$ files).\par}

\noindent\textbf{Use of AI.} AI systems generated and checked the proofs, code, figures, and text (with cross-family audits). No human mathematician has yet refereed the proof.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert} ($1214$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $10$ of $10$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $19$ of $22$ ($86\%$) proved in pure-kernel Lean~4; $3$ more proved in Lean given \href{https://arxiv.org/abs/1906.09279v1}{arXiv:1906.09279v1} Cor. 2.13.
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: 22/22 exact (cross-family; automated check only).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($30$ definitions ($16$ core + $14$ supporting), $22$ theorem signatures), $10$ of $12$ non-vacuity witnesses, $3$ domain examples, and $1$ standalone sanity check checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/microtransitive-banach-spaces-are-hilbert}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:main}: Main Theorem & Lean Kernel & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}Problem15.\allowbreak{}p15\_\allowbreak{}main\_\allowbreak{}theorem} \\
Corollary~\ref{cor:problem15}: Solution of Problem~1.5 & Lean Kernel & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}Problem15.\allowbreak{}p15\_\allowbreak{}solves\_\allowbreak{}problem\_\allowbreak{}1\_\allowbreak{}5} \\
Theorem~\ref{thm:1}: Master Density Rigidity & Lean Kernel & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}Problem15.\allowbreak{}p15\_\allowbreak{}theorem1} \\
Theorem~\ref{thm:2}: Microtransitivity to $\Lambda'$-LT & Lean Kernel & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}Problem15.\allowbreak{}p15\_\allowbreak{}theorem2} \\
Theorem~\ref{thm:3}: Infinite-dimensional $\Lambda$-LT rigidity & Lean Kernel & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}Problem15.\allowbreak{}p15\_\allowbreak{}theorem3} \\
Lemma~\ref{lem:X1}: Lemma~X1 (telescoping inequality) & Lean Kernel & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}spec\_\allowbreak{}x1} \\
Lemma~\ref{lem:D}: Lemma~D (discrete-orbit inequality) & Lean Kernel & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}spec\_\allowbreak{}lemma\penalty5000{}D} \\
Theorem~\ref{thm:A}: Theorem~A (unconditional bi-Lipschitz duality) & Lean Kernel & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}spec\_\allowbreak{}theorem\penalty5000{}A\_\allowbreak{}unconditional} \\
Corollary~\ref{cor:B}: Corollary~B (unconditional dual LT) & Lean Kernel & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}spec\_\allowbreak{}corollary\penalty5000{}B\_\allowbreak{}unconditional} \\
Corollary~\ref{cor:C}: Corollary~C (unconditional Hilbert iso.) & Lean Kernel & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}spec\_\allowbreak{}corollary\penalty5000{}C\_\allowbreak{}unconditional} \\
Corollary~\ref{cor:A-legacy}: Legacy Theorem~A signature & Lean (conditional) & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}spec\_\allowbreak{}theorem\penalty5000{}A} (proved in Lean given \href{https://arxiv.org/abs/1906.09279v1}{arXiv:1906.09279v1} Cor. 2.13) \\
Corollary~\ref{cor:B-legacy}: Legacy Corollary~B signature & Lean (conditional) & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}spec\_\allowbreak{}corollary\penalty5000{}B} (proved in Lean given \href{https://arxiv.org/abs/1906.09279v1}{arXiv:1906.09279v1} Cor. 2.13) \\
Corollary~\ref{cor:C-legacy}: Legacy Corollary~C signature & Lean (conditional) & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}spec\_\allowbreak{}corollary\penalty5000{}C} (proved in Lean given \href{https://arxiv.org/abs/1906.09279v1}{arXiv:1906.09279v1} Cor. 2.13) \\
Proposition~\ref{prop:isotropy-split}: Isotropy splitting and leaf invariance & Lean Kernel & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}Problem15.\allowbreak{}p15\_\allowbreak{}isotropy\_\allowbreak{}split} \\
Lemma~\ref{lem:lax-sym}: Lax symmetrization & Lean Kernel & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}Problem15.\allowbreak{}p15\_\allowbreak{}lax\_\allowbreak{}symmetrization} \\
Proposition~\ref{prop:newton-bch}: Newton--BCH local-to-global integration & Lean Kernel & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}Problem15.\allowbreak{}p15\_\allowbreak{}newton\_\allowbreak{}bch} \\
Lemma~\ref{lem:bounded-below}: Bounded-Below Lemma & Lean Kernel & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}Problem15.\allowbreak{}p15\_\allowbreak{}bounded\penalty5000{}Below\penalty5000{}Dim\_\allowbreak{}w2b} \\
Proposition~\ref{prop:slice-kill}: Euclidean-Slice Kill & Lean Kernel & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}Problem15.\allowbreak{}p15\_\allowbreak{}euclidean\_\allowbreak{}slice\_\allowbreak{}kill} \\
Proposition~\ref{prop:non-hermitian}: Non-Hermitian Law & Lean Kernel & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}Problem15.\allowbreak{}p15\_\allowbreak{}non\_\allowbreak{}hermitian\_\allowbreak{}law} \\
Proposition~\ref{prop:hermitian-kill}: Hermitian-Projection Kill & Lean Kernel & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}Problem15.\allowbreak{}p15\_\allowbreak{}hermitian\_\allowbreak{}projection\_\allowbreak{}kill} \\
Lemma~\ref{lem:casimir-split}: Casimir projection and cross-product closure & Lean Kernel & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}Problem15.\allowbreak{}p15\_\allowbreak{}casimir\_\allowbreak{}and\_\allowbreak{}su2\_\allowbreak{}closure} \\
Proposition~\ref{prop:discharged}: Pure-kernel UMST uniform convexity & Lean Kernel & \texttt{Microtransitive\penalty5000{}Banach\penalty5000{}Spaces\penalty5000{}Are\penalty5000{}Hilbert.\allowbreak{}Problem15.\allowbreak{}umst\penalty5000{}Implies\penalty5000{}Uniformly\penalty5000{}Convex\_\allowbreak{}pure} \\
\end{longtable}}

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{auxScalarChecks}{1837}{%
  \ifstrequal{#1}{checkCount}{14}{%
  \ifstrequal{#1}{corCEquivRows}{189}{%
  \ifstrequal{#1}{dTotalRows}{824}{%
  \ifstrequal{#1}{dyadicChecks}{132}{%
  \ifstrequal{#1}{flowAndSpinChecks}{144}{%
  \ifstrequal{#1}{l1IdentityCount}{50}{%
  \ifstrequal{#1}{l1StateCount}{118}{%
  \ifstrequal{#1}{mutantConstFourFailCount}{10}{%
  \ifstrequal{#1}{mutantCount}{10}{%
  \ifstrequal{#1}{mutantDropFailCount}{365}{%
  \ifstrequal{#1}{mutantPlusFailCount}{17}{%
  \ifstrequal{#1}{mutantTotalCount}{10}{%
  \ifstrequal{#1}{mutantXOneEpsFailCount}{10}{%
  \ifstrequal{#1}{nMaxOrbit}{40}{%
  \ifstrequal{#1}{newtonBchChecks}{12}{%
  \ifstrequal{#1}{orbitAmpPairs}{56}{%
  \ifstrequal{#1}{quaternionicChecks}{34}{%
  \ifstrequal{#1}{rModulusRows}{1648}{%
  \ifstrequal{#1}{rThmAPairs}{28}{%
  \ifstrequal{#1}{sliceKillChecks}{48}{%
  \ifstrequal{#1}{theoremEvalCount}{1555}{%
  \ifstrequal{#1}{totalExactChecks}{3392}{%
  \ifstrequal{#1}{x1TotalRows}{109}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{auxScalarChecks}{one thousand eight hundred thirty-seven}{%
  \ifstrequal{#1}{checkCount}{fourteen}{%
  \ifstrequal{#1}{corCEquivRows}{one hundred eighty-nine}{%
  \ifstrequal{#1}{dTotalRows}{eight hundred twenty-four}{%
  \ifstrequal{#1}{dyadicChecks}{one hundred thirty-two}{%
  \ifstrequal{#1}{flowAndSpinChecks}{one hundred forty-four}{%
  \ifstrequal{#1}{l1IdentityCount}{fifty}{%
  \ifstrequal{#1}{l1StateCount}{one hundred eighteen}{%
  \ifstrequal{#1}{mutantConstFourFailCount}{ten}{%
  \ifstrequal{#1}{mutantCount}{ten}{%
  \ifstrequal{#1}{mutantDropFailCount}{three hundred sixty-five}{%
  \ifstrequal{#1}{mutantPlusFailCount}{seventeen}{%
  \ifstrequal{#1}{mutantTotalCount}{ten}{%
  \ifstrequal{#1}{mutantXOneEpsFailCount}{ten}{%
  \ifstrequal{#1}{nMaxOrbit}{forty}{%
  \ifstrequal{#1}{newtonBchChecks}{twelve}{%
  \ifstrequal{#1}{orbitAmpPairs}{fifty-six}{%
  \ifstrequal{#1}{quaternionicChecks}{thirty-four}{%
  \ifstrequal{#1}{rModulusRows}{one thousand six hundred forty-eight}{%
  \ifstrequal{#1}{rThmAPairs}{twenty-eight}{%
  \ifstrequal{#1}{sliceKillChecks}{forty-eight}{%
  \ifstrequal{#1}{theoremEvalCount}{one thousand five hundred fifty-five}{%
  \ifstrequal{#1}{totalExactChecks}{three thousand three hundred ninety-two}{%
  \ifstrequal{#1}{x1TotalRows}{one hundred nine}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}%
}

%% file: main.bbl
\begin{thebibliography}{20}\ifams{\setlength{\itemsep}{-1pt}\setlength{\parskip}{0pt}}{}

\bibitem{arveson1974}
W.~Arveson,
\emph{On groups of automorphisms of operator algebras},
J.\ Funct.\ Anal.\ \textbf{15} (1974), 217--243, doi:\href{https://doi.org/10.1016/0022-1236(74)90034-2}{\nolinkurl{10.1016/0022-1236(74)90034-2}}.

\bibitem{auerbach1933}
H.~Auerbach,
\emph{Sur les groupes lin\'eaires born\'es (I)},
Studia Math.\ \textbf{4} (1933), 113--127, doi:\href{https://doi.org/10.4064/sm-4-1-113-127}{\nolinkurl{10.4064/sm-4-1-113-127}}.

\bibitem{ball1997}
K.~Ball,
\emph{An elementary introduction to modern convex geometry},
in \emph{Flavors of Geometry}, MSRI Publ.\ \textbf{31} (1997), 1--58.

\bibitem{becerra2002}
J.~Becerra Guerrero and A.~Rodr\'iguez-Palacios,
\emph{Transitivity of the norm on Banach spaces},
Extracta Math.\ \textbf{17} (2002), no.~1, 1--58.

\bibitem{brouwer1911}
L.~E.~J.~Brouwer,
\emph{\"Uber Abbildung von Mannigfaltigkeiten},
Math.\ Ann.\ \textbf{71} (1911), 97--115, doi:\href{https://doi.org/10.1007/BF01456931}{\nolinkurl{10.1007/BF01456931}}.

\bibitem{cabello2023wheeling}
F.~Cabello S\'anchez,
\emph{Wheeling around Mazur rotations problem},
Trans.\ Amer.\ Math.\ Soc.\ \textbf{376} (2023), no.~3, 2213--2235, \href{https://arxiv.org/abs/2109.01906}{arXiv:2109.01906}, doi:\href{https://doi.org/10.1090/tran/8829}{\nolinkurl{10.1090/tran/8829}}.

\bibitem{cabello2023dynamics}
F.~Cabello S\'anchez and J.~Cabello S\'anchez,
\emph{Dynamics of the semigroup of contractive automorphisms of Banach spaces},
J.\ Math.\ Anal.\ Appl.\ \textbf{526} (2023), no.~2, 127233, \href{https://arxiv.org/abs/2209.04652}{arXiv:2209.04652}, doi:\href{https://doi.org/10.1016/j.jmaa.2023.127233}{\nolinkurl{10.1016/j.jmaa.2023.127233}}.

\bibitem{cabello2020umst}
F.~Cabello S\'anchez, S.~Dantas, V.~Kadets, S.~K.~Kim, H.~J.~Lee, and M.~Mart\'in,
\emph{On Banach spaces whose group of isometries acts micro-transitively on the unit sphere},
J.\ Math.\ Anal.\ Appl.\ \textbf{488} (2020), no.~1, 124046, \href{https://arxiv.org/abs/1906.09279v1}{arXiv:1906.09279v1}, doi:\href{https://doi.org/10.1016/j.jmaa.2020.124046}{\nolinkurl{10.1016/j.jmaa.2020.124046}}.

\bibitem{cabello2022survey}
F.~Cabello S\'anchez, V.~Ferenczi, and B.~Randrianantoanina,
\emph{On Mazur rotations problem and its multidimensional versions},
S\~ao Paulo J.\ Math.\ Sci.\ \textbf{16} (2022), no.~1, 406--458, \href{https://arxiv.org/abs/2012.08344v2}{arXiv:2012.08344v2}, doi:\href{https://doi.org/10.1007/s40863-021-00234-3}{\nolinkurl{10.1007/s40863-021-00234-3}}.

\bibitem{dantas2024bpb}
S.~Dantas, S.~K.~Kim, H.~J.~Lee, and M.~Mazzitelli,
\emph{On various types of density of numerical radius attaining operators},
Linear Multilinear Algebra \textbf{72} (2024), no.~8, 1221--1238, \href{https://arxiv.org/abs/2010.00280}{arXiv:2010.00280}, doi:\href{https://doi.org/10.1080/03081087.2023.2176413}{\nolinkurl{10.1080/03081087.2023.2176413}}.

\bibitem{demoura2021}
L.~de Moura and S.~Ullrich,
\emph{The Lean 4 theorem prover and programming language},
in \emph{Automated Deduction -- CADE 28}, LNCS \textbf{12699}, Springer (2021), 625--635, doi:\href{https://doi.org/10.1007/978-3-030-79876-5_37}{\nolinkurl{10.1007/978-3-030-79876-5_37}}.

\bibitem{dixmier1950}
J.~Dixmier,
\emph{Les moyennes invariantes dans les semi-groupes et leurs applications},
Acta Sci.\ Math.\ (Szeged) \textbf{12} (1950), Pars~A, 213--227.

\bibitem{ferenczi2024envelopes}
V.~Ferenczi and J.~L\'opez-Abad,
\emph{Envelopes in Banach spaces},
Banach J.\ Math.\ Anal.\ \textbf{18} (2024), no.~3, Paper No.~59, \href{https://arxiv.org/abs/2112.11795}{arXiv:2112.11795}, doi:\href{https://doi.org/10.1007/s43037-024-00346-w}{\nolinkurl{10.1007/s43037-024-00346-w}}.

\bibitem{heinrich1980}
S.~Heinrich,
\emph{Ultraproducts in Banach space theory},
J.\ Reine Angew.\ Math.\ \textbf{313} (1980), 72--104, doi:\href{https://doi.org/10.1515/crll.1980.313.72}{\nolinkurl{10.1515/crll.1980.313.72}}.

\bibitem{hopf1931}
H.~Hopf,
\emph{\"Uber die Abbildungen der dreidimensionalen Sph\"are auf die Kugelfl\"ache},
Math.\ Ann.\ \textbf{104} (1931), 637--665, doi:\href{https://doi.org/10.1007/BF01457962}{\nolinkurl{10.1007/BF01457962}}.

\bibitem{lorch1939}
E.~R.~Lorch,
\emph{Means of iterated transformations in reflexive vector spaces},
Bull.\ Amer.\ Math.\ Soc.\ \textbf{45} (1939), no.~12, 945--947, doi:\href{https://doi.org/10.1090/S0002-9904-1939-07122-X}{\nolinkurl{10.1090/S0002-9904-1939-07122-X}}.

\bibitem{mathlib2020}
The mathlib Community,
\emph{The Lean mathematical library},
in \emph{Proc.\ 9th ACM SIGPLAN Int.\ Conf.\ Certified Programs and Proofs (CPP 2020)}, 367--381, \href{https://arxiv.org/abs/1910.09336}{arXiv:1910.09336}, doi:\href{https://doi.org/10.1145/3372885.3373824}{\nolinkurl{10.1145/3372885.3373824}}.

\bibitem{peterweyl1927}
F.~Peter and H.~Weyl,
\emph{Die Vollst\"andigkeit der primitiven Darstellungen einer geschlossenen kontinuierlichen Gruppe},
Math.\ Ann.\ \textbf{97} (1927), 737--755, doi:\href{https://doi.org/10.1007/BF01447892}{\nolinkurl{10.1007/BF01447892}}.

\bibitem{rosenthal1986}
H.~P.~Rosenthal,
\emph{Functional Hilbertian sums},
Pacific J.\ Math.\ \textbf{124} (1986), no.~2, 417--467, doi:\href{https://doi.org/10.2140/pjm.1986.124.417}{\nolinkurl{10.2140/pjm.1986.124.417}}.

\bibitem{teschl2014}
G.~Teschl,
\emph{Mathematical Methods in Quantum Mechanics}, 2nd ed.,
Grad.\ Stud.\ Math.\ \textbf{157}, Amer.\ Math.\ Soc.\ (2014), doi:\href{https://doi.org/10.1090/gsm/157}{\nolinkurl{10.1090/gsm/157}}.

\end{thebibliography}
